\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\newsavebox\pandoc@box
\newcommand*\pandocbounded[1]{% scales image to fit in text height/width
  \sbox\pandoc@box{#1}%
  \Gscale@div\@tempa{\textheight}{\dimexpr\ht\pandoc@box+\dp\pandoc@box\relax}%
  \Gscale@div\@tempb{\linewidth}{\wd\pandoc@box}%
  \ifdim\@tempb\p@<\@tempa\p@\let\@tempa\@tempb\fi% select the smaller of both
  \ifdim\@tempa\p@<\p@\scalebox{\@tempa}{\usebox\pandoc@box}%
  \else\usebox{\pandoc@box}%
  \fi%
}
\def\fps@figure{htbp}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\makeatletter
\@ifundefined{xmpquote}{}{}
\makeatother
\hypersetup{
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\author{}
\date{}

\usepackage{etoolbox}
\AtBeginEnvironment{longtable}{\small}
\begin{document}

\section{Polynomial Fault Detection Without Bounded Width: Exact
Reachable Sets in Priority
Controllers}\label{polynomial-fault-detection-without-bounded-width-exact-reachable-sets-in-priority-controllers}

Idris Ali Shaik\\
Independent researcher (unaffiliated)\\
shaikidris@apache.org

\textbf{Preprint, version 1.1, 22 October 2026.}

\subsection{Abstract}\label{abstract}

Circuit-width restrictions explain several polynomial cases of automatic
test pattern generation. We give a different explanation for an
arbitrary-size extension of the c432 priority controller, including a
subfamily with linear treewidth and net cut-width in its native layout.
For a specified first-stage bridge fault, we characterize exactly the
reachable qualifier sets and construct a primary input realizing each
one. On drive-one inputs where the first selector flag changes, the
healthy set is the target singleton; the faulty sets are precisely the
target-containing sets with one request bus and all nonempty sets with
at least two buses. Drive zero is undetectable. This image reduces
detection to comparing decoder values on sets. For supplied guarded
decoders, built from zero, positive channel leaves, disjunction and
conjunction of one computed child with negative channel literals,
supporting paths and dual-Horn reasoning find a detecting set in
\(O((n+q)G)\) time for \(n\) channels, \(q\) outputs and counted decoder
size \(G\), or \(O(G)\) for formula forests. Unsatisfiable instances of
the complete guarded native CNF encoding have resolution refutations
with \(O(N^3)\) inferences, where \(N\) is the encoding size. Detection
is P-complete, while minimum-set optimization and counting detecting
sets are NP-hard and \#P-complete, respectively. A specified
final-qualifier stuck-at fault makes detection NP-complete on shared
guarded decoders. The exact first-stage bridge-image statements are
formalized in Lean and registered as PALOMAR-2026-10-19-000010, version
1.

\subsection{1. Introduction}\label{introduction}

Automatic test pattern generation asks for a primary input on which a
fault-free circuit and its faulty copy disagree at an observed output.
The decision problem is NP-complete for general combinational circuits
{[}IS75, FT82{]}. Several polynomial cases are explained by structural
restrictions: fanout-free logic, Fujiwara's \(k\)-bounded circuits, and
bounded-input blocks with bounded block-graph treewidth {[}Fuj90,
CAB90{]}. Under bounded fan-in and fan-out assumptions, {[}PCK99{]}
obtains polynomial time for logarithmic net cut-width. The question here
is whether detection can remain polynomial in a natural controller
family whose native circuits escape these width restrictions.

We study an arbitrary-size extension of the c432 selector. The published
description calls c432 a 27-channel interrupt controller: three 9-bit
request buses sharing nine enable bits {[}HYH99{]}. These give \(n=9\),
\(b=3\) in our notation. Hansen and Hayes used that high-level
description for test generation on the fixed netlist {[}HH95{]}. We
retain its selector recurrence for every channel count \(n\) and bus
count \(b\). The qualifier set contains every enabled channel with a
lexicographically maximal request vector. Our outputs are supplied
decoders of these qualifiers, before the later channel encoder in the
published model. The fault is the first-stage bridge interface extracted
from the Nemesis encodings {[}FL91, Lar92{]}. It has a target channel
\(t\), a disjoint nonempty set of driver channels, and a drive
\(d \in \{0,1\}\). Section 3 specifies its equations and the otherwise
unrestricted primary inputs. We call the fault-free copy \emph{healthy}
and the specified complete gate encoding the \emph{native encoding}.

The width obstruction already occurs in a one-bus, single-output
subfamily with no shared internal decoder gates. Proposition 6.11 gives
native layouts of size \(N\) with treewidth and net cut-width
\(\Omega(N)\). For every partition into blocks with at most \(K\) input
signals and block-graph treewidth \(w\), it also gives
\(K(w+1)=\Omega(N)\). These instances therefore lie outside fixed
\((K,w)\) and logarithmic cut-width restrictions, while their
supplied-structure detection problem is solvable in linear time.
Proposition 6.10 gives a separate \(K_{n,b}\) minor in the native CNF's
primal and incidence graphs. These comparisons concern the specified
layouts and encodings; they do not assert width lower bounds for every
equivalent representation.

The central contribution is an exact, size-uniform description of the
fault's image, together with a primary input realizing every admissible
qualifier set. It removes the need to search the physical controller
when deciding which decoder values can change. For the guarded decoder
syntax, this comparison is solved by supporting paths and the classical
linear-time Horn algorithm {[}DG84{]}. The contribution is the image
characterization and its constructive composition with those methods.
The two-copy SAT encoding {[}Lar92{]}, Horn satisfiability, and the
source hardness results used below are established tools. Section 10
gives the precise attribution and the limits of the priority assessment.

The exact first-stage bridge-image statements have a registered Lean
formalization {[}Sha26a{]}. Registered selections also cover
supplied-structure detection and extensions {[}Sha26b{]}; Section 13
lists their precise scope and the other formal packages, separately from
whole-statement correspondence.

\subsubsection{1.1. From the image to detection and its
boundaries}\label{from-the-image-to-detection-and-its-boundaries}

Theorem 4.1 supplies the common interface. An eligible set is the set of
channels whose qualifiers are one. The first selector flag records
whether the first bus has an enabled requester in the healthy copy.
Drive zero leaves the observed qualifiers unchanged. If the first flags
agree, all subsequent stages and qualifiers agree as well. For drive
one, whenever those flags differ, the healthy set is the target
singleton \(\{t\}\). The faulty set can be any set containing \(t\) with
one bus, or any nonempty set with at least two buses. The realization
part of the theorem produces a primary input for each set. Corollary 4.2
therefore reduces detection to finding a reachable set on which a
decoder differs from its value on \(\{t\}\).

\pandocbounded{\includegraphics[keepaspectratio,alt={Dependencies of the bridge results}]{figures/dependency-figure.pdf}}

\emph{Figure 1. Main dependencies. The image is the common interface;
the branches require the additional ingredients named on the arrows. The
native refutation branch also uses the guarded-decoder argument. The
width constructions in Propositions 6.10 and 6.11 provide the structural
comparison independently of the decision procedure.}

A guarded decoder is an acyclic circuit built from zero, positive
channel leaves, disjunction, and conjunction of one computed child with
negative channel guards. For a healthy-zero output, every true
evaluation has a supporting path ending at one positive channel. This
reduces the search to singletons, with the forced target adjoined in the
one-bus case. For a healthy-one output, making it false is a dual-Horn
condition, solved by a greatest-model computation. Theorem 5.1
constructs a detecting eligible set in \(O((n+q)G)\) time; the
realization step writes a primary-input test in an additional \(O(N)\).
Theorem 5.6 reduces the decoder work to \(O(G)\) when internal gates are
not shared. Repeated channel leaves are allowed. Thus even the
linear-width subfamily above admits linear-time detection and test
construction once its circuit roles are supplied.

The image also makes the boundaries precise. Proposition 5.3 combines
the dual-Horn embedding with monotone circuit-value P-completeness
{[}Gol77; GHR95, Theorem 6.2.2{]}. It already applies to one healthy-one
formula with at most two negative guards per term. Together with the
polynomial upper bound, this gives P-completeness under logspace
reductions. Uniform polylogarithmic parallel time with polynomially many
processors would imply \(\mathrm{P}=\mathrm{NC}\), and deterministic
logarithmic space would imply \(\mathrm{P}=\mathrm{L}\); no superlinear
sequential lower bound follows. Separately, the graph-cover embedding
transfers classical vertex-cover optimization and counting hardness and
the expander-CNF representation bound {[}Kar72, PB83, BCMS15{]}. These
use additional reductions on the reachable sets. The native resolution
bound uses explicit gate derivations of the selector invariants and
guarded comparison, rather than only the semantic equivalence.

The remaining results delimit the model. Section 7 classifies the basis
consisting of disjunction, conjunction of two computed children, and
negative channel guarding; it also bounds the effect of limiting the
number of those conjunctions. Proposition 4.5 extends the image to a
specified stage-local bridge. Theorem 4.6 describes the exact pairs for
a final-qualifier stuck-at fault, generalizing the fixed observation in
Theorem 4.4. On this pair image guarded-DAG detection is NP-complete,
whereas unshared formulas remain polynomial (Theorems 7.8 and 7.9).
Appendix D gives a compatible-path algorithm parameterized by the
multi-positive clauses of the opposite zero encoding. Appendix A
specifies how to verify a supplied representation against a CNF;
acceptance permits the guarded decision procedure. Failure to recover or
verify a representation returns \texttt{OPEN} and establishes neither
nonmembership nor unsatisfiability. The worst-case cost of finding the
roles remains open.

The table lists one theorem for each question. The bounds that decide,
extend, or enumerate take the selector roles and the decoder as input.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Question
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Statement
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Which faulty qualifier sets occur? & Exact sets and a primary input for
each & Theorem 4.1 \\
Does a detecting test exist for the first-stage bridge? & \(O((n+q)G)\);
unshared formulas \(O(G)\) & Theorems 5.1, 5.6 \\
Which images extend to other specified fault interfaces? & Stage-local
bridge image; exact final-qualifier stuck-at pairs & Proposition 4.5,
Theorem 4.6 \\
Does final-qualifier stuck-at detection remain polynomial? & NP-complete
on guarded DAGs; \(O(G^2)\) on formula forests & Theorems 7.8, 7.9 \\
Do bounded-width conditions cover the family? & Native treewidth at
least \(\min(n,b)\); a linear-width subfamily with \(K(w+1)=\Omega(N)\)
for every gate partition & Propositions 6.10, 6.11 \\
How hard is this polynomial decision? & P-complete under logspace
reductions, for one healthy-one formula & Proposition 5.3 \\
Can a partial qualifier assignment be extended, and can the sets be
enumerated? & Polynomial extension and polynomial-delay enumeration &
Theorem 5.4, Corollary 5.5 \\
Can detecting eligible sets be minimized or counted, full native models
counted, or all detecting inputs compactly represented? & NP-hard
eligible-set minimization, \#P-complete eligible-set and native-model
counting, exponential DNNF lower bound & Corollary 6.5, Theorems 6.8,
6.9 \\
Which added gates preserve a polynomial algorithm? & Each proper subset
of the three operations is polynomial; all three are NP-complete; \(k\)
binary conjunctions of computed children give XP, with an FPT/W{[}1{]}
split by the healthy value & Theorems 7.4--7.6 \\
Do UNSAT instances of the guarded family's specified native encoding
have short proofs? & An ordinary resolution refutation of \(O(N^3)\)
inferences & Theorem B.1 \\
\end{longtable}
}

Here \(G\) counts all \(n\) channel inputs, decoder nodes, and child,
guard and output incidences; \(N\) counts variables and literal
occurrences in the native CNF. The formula-forest and
bounded-conjunction algorithms read an indexed decoder DAG and are
separate from native CNF recognition and proof export. Their indices
occupy logarithmic-size machine words. The bounds count word operations
and working words. Bit-level reading, the bit cost of weights, and the
size of the written output are charged where the statements say so. The
upper bounds and the P-completeness, NP-completeness, \#P-completeness,
and representation bounds are unconditional. Reading W{[}1{]}-hardness
as the absence of an FPT algorithm requires
\(\mathrm{FPT} \ne  \mathrm{W}[1]\). Corollary 7.7 uses the Exponential
Time Hypothesis for its exponent, through the hypothesis of {[}CHKX06,
Theorem 5.5{]} recorded in Section 2. No result separates P from NP.

\subsubsection{1.2. Scope}\label{scope}

Two companions use the qualifier sets as an application and are not
required here. The reachability companion {[}Sha26B{]} studies paths
that avoid channel-specific vertices and gives conditional fine-grained
bounds under separately named hypotheses. The factor companion
{[}Sha26C{]} studies conjunctions of guarded factors and transfers
binary-CSP and graph-class bounds to that representation. The SATLIB
audit {[}Sha26U{]} and the structural note {[}Sha26S{]} record benchmark
and width comparisons. Neither those comparisons nor the timing panel
proves the uniform theorems. On every generated decision instance in
Section 9, MiniSat and Glucose were faster than the family
implementation. The panel checks the implementation and records its
cost.

Section 2 fixes the notation used in the reductions and the proof bound.
Section 3 defines the controller. Section 4 proves the reachable sets.
Section 5 gives the decision procedure and its P-completeness. Sections
6 and 7 give the boundaries for optimization, counting, compilation,
width, and gate basis, including the stuck-at boundary. Appendix D
studies compatible paths and zero constraints. Section 8 and Appendices
A and B give the CNF contract and the resolution construction. Section 9
reports the finite checks. Section 10 matches each cited theorem with
the use made of it. Section 11 lists the open obligations.

\subsection{2. Preliminaries}\label{preliminaries}

\textbf{Circuits and CNF.} The symbol \(\oplus\) denotes XOR and
multiplication denotes AND. Gates are AND, OR, and XOR with bounded
fan-in, encoded by the standard complete clause blocks (Tseitin
encoding). A \emph{detection formula} conjoins a healthy copy, a faulty
copy, a fault-activation constraint, and the requirement that some
observed output differs {[}Lar92{]}. The bridge interface is an abstract
Boolean model extracted from the SATLIB/Nemesis encodings {[}FL91,
Lar92{]}. Admitting both drive values is a mathematical generalization;
it does not assert that a particular physical CMOS bridge has both
behaviors.

For signed input literals \(l_j\) and a fresh output variable \(z\), the
complete gate blocks are as follows. Constants use a unit clause.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Gate
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Clauses
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(z = \bigwedge_j l_j\) & \(\neg z \lor l_j\) for each \(j\);
\(z \lor \bigvee_j \neg l_j\) \\
\(z = \bigvee_j l_j\) & \(z \lor \neg l_j\) for each \(j\);
\(\neg z \lor \bigvee_j l_j\) \\
\(z = x \oplus y\) & \(x \lor y \lor \neg z\);
\(\neg x \lor \neg y \lor \neg z\); \(x \lor \neg y \lor z\);
\(\neg x \lor y \lor z\) \\
\(z = l\) & \(\neg z \lor l\); \(z \lor \neg l\) \\
\end{longtable}
}

Larger conjunctions and disjunctions use acyclic bounded-fan-in trees.
Complete blocks specify both directions of a gate identity; an isolated
implication is insufficient for role recovery. Signed aliases can be
contracted after their two-clause equality or disequality is checked.

\textbf{Functional extension.} In a finite acyclic circuit with one
complete defining gate per internal variable, every valuation of all
free roots extends uniquely to the defined gate variables. Topological
evaluation constructs the extension; induction in the same order proves
uniqueness. Appending fixed-drive and observation assertions either
retains that extension or excludes it. Optional activity variables and
other existentially projected private auxiliaries may have multiple
extensions. The native-model counting theorem uses the complete
functional miter.

\textbf{Compilation.} A DNNF is a negation-normal-form circuit whose AND
children have disjoint variable sets. OR children need not be disjoint
or deterministic. Its size here is its wire count. An OBDD tests
variables in one fixed order along every path. These representations
encode all satisfying assignments, rather than only a decision or one
witness.

\textbf{Horn and dual-Horn.} A clause is \emph{Horn} if it has at most
one positive literal and \emph{dual-Horn} if it has at most one negative
literal. A formula is \emph{renamable Horn} if consistently
complementing some variables makes every clause Horn. A \emph{2-CNF} has
at most two literals per clause, including unit and empty clauses. A
satisfiable dual-Horn formula has a unique greatest model, which is
computable in linear time by downward propagation from the all-true
assignment {[}DG84{]}.

\textbf{Width parameters.}

\begin{itemize}
\tightlist
\item
  \emph{Treewidth} and \emph{pathwidth} are taken on the primal graph of
  a formula or the undirected producer-consumer graph of a circuit. The
  latter has vertices for gates, primary inputs and primary outputs,
  with an edge for each signal connection; signs do not affect
  adjacency.
\item
  \emph{Cut-width} is defined on a circuit hypergraph whose vertices are
  gates, primary inputs and outputs, and whose hyperedges are signal
  nets. Under a linear vertex order it is the maximum number of nets
  crossing a cut {[}PCK99{]}.
\item
  The \emph{two-section graph} of a hypergraph has the same vertices and
  joins exactly those pairs of distinct vertices that share a hyperedge.
\item
  For a linear vertex order, its \emph{vertex separation} is the maximum
  number of vertices to the left of a cut that have a neighbor to the
  right. The vertex separation of a graph is the minimum over all such
  orders; it equals pathwidth {[}Kin92{]}.
\item
  We distinguish blocks with at most \(K\) inputs and a block graph of
  treewidth at most \(w\) {[}CAB90{]} from Fujiwara's \(K\)-bounded
  circuits, which also restrict reconvergent paths in the block DAG
  {[}Fuj90, PCK99{]}. The quantitative block obstruction below applies
  to each fixed \((K,w)\). For a partition of the gates, the block graph
  joins distinct blocks whenever a gate in one supplies a signal to a
  gate in the other. A block input is a distinct signal entering from
  outside the block, including a primary-input signal; repeated uses of
  that signal count once. If a block-graph convention also joins
  consumers sharing an external signal, the resulting graph contains
  this producer-consumer block graph. Adding such edges cannot decrease
  treewidth, so Proposition 6.11 applies to that convention as well.
\end{itemize}

\textbf{Resolution.} Refutations are DAG-like with no extension
variables. A clause passes the \emph{reverse unit propagation} (RUP)
test when adding units that falsify all its literals to the current
clauses yields a unit-propagation contradiction. For a non-tautological
requested clause, reversing this propagation conflict gives an
ordinary-resolution derivation of a subclause of that clause. Stronger
subclauses are retained. Tautological goals are omitted; weakening is
not used to force an exact requested clause.

\textbf{Parameterized bounds.} FPT means a running time \(f(k)G^c\) for
a computable function \(f\) and a constant \(c\) independent of \(k\);
XP allows the exponent to depend on \(k\). Parameterized Clique is
W{[}1{]}-complete. The Exponential Time Hypothesis (ETH) asserts that
3-SAT on \(v\) variables has no \(2^{o(v)}\)-time algorithm, apart from
a polynomial input-length factor. Chen, Huang, Kanj and Xia {[}CHKX06,
Theorem 5.5{]} exclude \(f(r)m^{o(r)}\) time for Clique, for any
computable \(f\), unless every SNP problem is solvable in subexponential
time; \(m\) is the input length. ETH implies the required non-collapse
assumption. Since a graph on \(p\) vertices has polynomial encoding
length, this supplies the \(f(r)p^{o(r)}\) exclusion under ETH.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{3. The controller family}\label{the-controller-family}

The model follows the high-level c432 description {[}HYH99{]}. Channel
\(i\), with \(1 \le  i \le  n\), has an enable \(e_i\) and requests
\(r_{ij}\) on buses \(1 \le  j \le  b\), where \(n,b \ge  1\). All of
these are independent primary inputs, with no additional restrictions.
Write \(x_i = e_i r_{i1}\) and \(P_1 = \bigvee_i x_i\).

\textbf{Selector stages.} The flags and masks of one copy are

\[
\begin{aligned}
q_{i1}&=P_1\oplus\neg x_i,\\
t_{ij}&=e_i r_{ij}\land\bigwedge_{k<j}q_{ik}, & P_j&=\bigvee_i t_{ij},\\
q_{ij}&=P_j\oplus\neg t_{ij} &&(j\ge2).
\end{aligned}
\]

and the final \emph{qualifiers} are
\(h_i=e_i\land\bigwedge_j(\neg P_j\lor r_{ij})\). For healthy flags this
recurrence implements lexicographic priority selection. Write
\(t_{i1}=x_i\). Since \(a \oplus  \neg c\) is one exactly when \(a=c\),
the mask \(q_{ij}\) is one exactly when \(P_j=t_{ij}\), for every \(j\).
For an enabled channel whose earlier masks are all one,
\(t_{ij}=r_{ij}\); for every other channel, \(t_{ij}=0\). If no channel
is enabled, every flag and qualifier is zero. Otherwise the enabled
channels whose masks through bus \(j\) are all one form the population
\(C_j\) of the prefix-survivor invariant below, started from the enabled
channels, and \(P_j\) is its flag \(p_j\). The \emph{eligible set} of an
input is \(\{i : h_i = 1\}\). Empty conjunctions and disjunctions have
values one and zero, respectively. In the statements below, the
fault-free copy is the healthy copy.

In the c432 behavioral model {[}HYH99{]}, modules M1--M4 provide this
selector and qualifier interface. With \(n=9\), \(b=3\) and active-high
requests \(r_{i1}=\neg A_i\), \(r_{i2}=\neg B_i\), \(r_{i3}=\neg C_i\),
the flags are \texttt{PA,PB,PC}, the first two mask vectors are
\texttt{X1,X2}, and the qualifier vector is the complement of \(I\). The
published description counts the three request buses as 27 request
channels; our \(n\) counts their nine shared enabled positions. The
qualifier vector retains all ties between maximal request vectors.
Module M5 subsequently maps that vector to the four encoded channel
outputs. Our image theorem concerns the qualifier vector before that
encoding; detection observes the specified functions of that vector, and
direct bus observations have the separate contract stated below.

\textbf{Prefix-survivor invariant.} Let \(C_0\) be a finite nonempty
candidate population, and suppose each processed flag is computed from
the current population. Set

\[
p_j=\bigvee_{i\in C_{j-1}}r_{ij},\qquad
C_j=\{i\in C_{j-1}:r_{ij}=p_j\}.
\]

Then \(C_j\) is nonempty and consists exactly of the channels in \(C_0\)
with lexicographically greatest processed request prefix. If \(p_j=0\),
every candidate requests zero and survives. If \(p_j=1\), at least one
requester survives, and exactly the candidates with the larger available
next bit remain. Induction proves both assertions, retaining all ties.

\textbf{Bridge fault model.} Here \(n \ge  2\). Choose a target \(t\), a
nonempty driver set \(S\) not containing \(t\), and let \(T\) be the
remaining channels. Write

\[
\begin{aligned}
U&=\neg x_t, & D&=\bigwedge_{i\in S}\neg x_i, & R&=\bigwedge_{i\in T}\neg x_i,\\
P_1&=\neg(UDR), & P'_1&=\neg(WDR).
\end{aligned}
\]

Here \(W\) is the value of the target term \(U\) as seen by the faulty
first flag. The recovered fault interface forces
\((U, D, W) = (1-d, d, d)\) for a drive \(d\) in \(\{0, 1\}\). The
faulty copy runs the same stages from \(P'_1\) and has qualifiers
\(h'_i\). The overwritten first flag is not a computed flag on the
initial enabled population. In the separating drive-one cofactor, where
\(P_1=1\), \(P'_1=0\) and every non-target first local request is zero,
apply the prefix-survivor invariant to the suffix beginning at bus two,
seeded by the enabled non-target channels; treat an empty seed
separately. The final faulty qualifier set may additionally contain the
target, so it need not equal the suffix candidate population.

\textbf{Observation.} Decoder functions \(F_1, \ldots , F_q\) read the
qualifiers of each copy. The fault is \emph{detected} by an input if
\(F_k(h) \ne  F_k(h')\) for some \(k\). The detection theorem observes
functions of the qualifier vector. Direct observations of selector flags
constitute an additional interface, handled separately in the compact
implementation described in Appendix A.

\textbf{Stuck-at model (SSA).} The observed output is
\(y = \neg h_s \land \bigvee_{i \ne  s} h_i\), with an empty OR equal to
0. The active-low request branch at channel \(t\), bus \(j\), is stuck
at \(z\) only inside the final qualifier: that qualifier uses
\(r'_{tj} = 1-z\). Every other occurrence of the request, including its
selector input, retains the healthy value.

\subsection{4. Exact reachable sets}\label{exact-reachable-sets}

Section 3 gives the fault-free recurrence and the bridge drive. This
section determines the qualifier sets those equations can produce, and
gives a primary input for each set that occurs. Section 5 uses Corollary
4.2 for the detection reduction and Theorem 4.1 to realize a detecting
set as a primary input. Theorem 4.4 separately classifies the specified
stuck-at observation and is not an input to the bridge algorithm.

\textbf{Theorem 4.1 (bridge faults).} With drive 0, no input detects the
fault. With drive 1, every input whose first flags differ has healthy
eligible set \(\{t\}\). As the input ranges over these drive-one inputs
with differing first flags, the faulty eligible sets that occur are
exactly

\[
R_{n,b,t}=\begin{cases}
\{K\subseteq[n]:t\in K\},&b=1,\\
\{K\subseteq[n]:K\ne\varnothing\},&b\ge2.
\end{cases}
\]

\emph{Proof.}

\emph{Drive 0.} \(D = 0\) forces \(P_1 = P'_1 = 1\). The identical tails
then agree stage by stage.

\emph{Drive 1.} \(U = 0\) gives \(x_t = 1\), and \(D = 1\) gives
\(x_i = 0\) for every driver. If \(R = 0\), both flags are 1 and nothing
differs. So assume \(R = 1\); then \(P_1 = 1\), \(P'_1 = 0\), and
\(x_i = 0\) for all \(i \ne  t\).

\emph{Healthy copy.} The first mask keeps only \(t\). The later flags
equal \(t\)'s request suffix, so the eligible set is \(\{t\}\).

\emph{Faulty copy.} The first mask excludes \(t\) and keeps every other
enabled channel.

\begin{itemize}
\tightlist
\item
  If there is no such channel, the later flags are 0 and the set is
  \(\{t\}\).
\item
  Otherwise let \(M\) be the lexicographically greatest request suffix
  among those channels. By the prefix-survivor invariant applied from
  bus two and seeded by these channels, the later flags equal \(M\), and
  such a channel qualifies exactly when its suffix equals \(M\): any
  other suffix covering \(M\)'s one-bits would be larger. The target
  qualifies exactly when its suffix covers \(M\) coordinatewise:
  \(M_j = 1\) implies \(r_{tj} = 1\) for every \(j \ge  2\).
\end{itemize}

In both cases the set is nonempty, and it contains \(t\) when \(b = 1\).

\emph{Realization.} Let \(K\) be a set in \(R_{n,b,t}\).

\begin{itemize}
\tightlist
\item
  If \(t \in K\): enable exactly \(K\), set \(r_{t1} = 1\), and set all
  other requests to 0.
\item
  If \(t \notin  K\) (so \(b \ge  2\)): enable exactly
  \(K \cup  \{t\}\), set \(r_{t1} = 1\) as the only first request, set
  \(r_{i2} = 1\) exactly for \(i \in K\), and set every remaining
  request to zero.
\end{itemize}

Both inputs satisfy \(U = 0\), \(D = R = W = 1\) and produce the
required pair of sets. \ensuremath{\square}

For example, with target \(t\), two buses and a desired non-target
singleton \(\{i\}\), enable \(t\) and \(i\), request bus one only at
\(t\), and request bus two only at \(i\). Every other request is zero.
The healthy qualifiers are \(\{t\}\) and the faulty qualifiers are
\(\{i\}\). Additional buses can have all requests zero.

Figure 2 follows the two realization regimes through the intermediate
mask and the final qualifier test. The target can qualify after leaving
the faulty first mask; a second bus can instead exclude it from the
final set.

\pandocbounded{\includegraphics[keepaspectratio,alt={Healthy and faulty controller evaluations for one and two buses}]{figures/controller-image-transition.pdf}}

\emph{Figure 2. Two drive-one separating inputs with target \(t\),
driver \(a\), and three channels. Within each panel both copies share
the displayed primary input. In (a), the faulty first mask removes the
target, but the final qualifier test admits it again, producing
\(\{t,a\}\). In (b), the second bus excludes the target and produces
\(\{a,b\}\). The decoder \(h_a\) distinguishes the copies in both cases.
Arrows follow circuit evaluation; the intermediate mask and the final
eligible set are distinct objects.}

\textbf{Corollary 4.2.} Detection holds if and only if \(d = 1\) and
there exist \(K \in R_{n,b,t}\) and \(k\) with
\(F_k(\mathbf{1}_K)\ne F_k(\mathbf{1}_{\{t\}})\).

For fixed \(n \ge  2\), target, drive and qualifier-only decoder
functions, and independent unrestricted primary inputs, detection is
independent of the choice of nonempty driver set disjoint from the
target. All bus counts at least two give the same existence answer.
Every detecting eligible set has a realization using requests on at most
the first two buses. These claims follow directly from the image and
canonical realizations in Theorem 4.1. The bus threshold is strict: with
drive one, \(F(h)=h_t\) cannot detect with one bus but detects a
non-target singleton with two buses. These existence statements do not
equate input distributions, native-model counts or detection under
additional request constraints.

\textbf{Lemma 4.3 (the nonemptiness constraint is global).} Let
\(R_n = \{h : \bigvee_i h_i = 1\}\). Every projection of \(R_n\) onto a
proper subset of coordinates is the full cube. Hence any conjunction of
constraints on proper coordinate subsets that is valid on \(R_n\) admits
the unreachable vector \(h = 0\).

For \(b \ge  2\) and the decoder \(F = \bigvee_i h_i\), such a
relaxation wrongly reports a detecting state, while the exact one-clause
constraint shows the problem is UNSAT.

\emph{Proof.} A partial row containing a 1 extends with zeros. An
all-zero partial row extends by setting one outside coordinate to 1. \ensuremath{\square}

\textbf{Theorem 4.4 (stuck-at qualifier faults).} For \(n = 1\) the
fault is undetectable. For \(n \ge  2\):

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Stuck value of the active-low branch & Fault channel & Detectable? \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 (asserts a request) & \(t \ne  s\) & No \\
0 & \(t = s\) & Yes \\
1 (suppresses a request) & any \(t\) & Yes \\
\end{longtable}
}

\emph{Proof.}

\emph{The ``No'' row.} Asserting a request can only raise \(h_t\) from 0
to 1, and only when \(P_j = 1\) while the healthy \(r_{tj} = 0\). A
channel \(k \ne  t\) with request vector equal to the flags is then
already eligible.

\begin{itemize}
\tightlist
\item
  If \(h_s = 1\), the output is 0 both before and after the fault.
\item
  Otherwise \(k \ne  s\), so the OR over ordinary channels is already 1.
\end{itemize}

\emph{The ``Yes'' rows.} In each case, let \(u \ne  t\), enable only the
named channels, and set all unlisted requests to 0. Write
\(\varepsilon_j\) for the request vector with only bus \(j\) set.

\begin{itemize}
\tightlist
\item
  Stuck-0 at \(t = s\): give \(t\) the zero vector and \(u\) the vector
  \(\varepsilon_j\).
\item
  Stuck-1 at \(t \ne  s\): enable only \(t\), with vector
  \(\varepsilon_j\).
\item
  Stuck-1 at \(t = s\): give both \(t\) and \(u\) the vector
  \(\varepsilon_j\).
\end{itemize}

Each input activates the fault and changes the output. \ensuremath{\square}

\subsubsection{4.1. Bridges at a specified selector
stage}\label{bridges-at-a-specified-selector-stage}

The image argument also applies to a stage-local version of the bridge
interface. Fix \(j\) with \(1 \le  j \le  b\). Both copies compute the
same prefix through bus \(j-1\). At bus \(j\), replace \(x_i\) in the
bridge equations of Section 3 by the actual local term \(t_{ij}\) (with
\(t_{i1}=x_i\)), impose the same drive triple \((U,D,W)=(1-d,d,d)\), and
continue the faulty recurrence from the overwritten flag. This defines a
Boolean fault interface on those local terms; primary inputs remain
unrestricted.

\textbf{Proposition 4.5 (stage-local bridge image).} For this interface,
drive zero is undetectable. In the separating drive-one case the healthy
eligible set is \(\{t\}\). The faulty image is all sets containing \(t\)
when \(j=b\), and all nonempty sets when \(j<b\). Every admitted set has
a primary-input realization with requests on at most buses \(j\) and
\(j+1\).

\emph{Proof.} Drive zero makes the two flags at bus \(j\) equal; their
prefixes and all later computations therefore agree. With drive one,
unequal flags require a true local request only at \(t\). Let \(C\) be
the healthy candidate population immediately before bus \(j\). It
contains \(t\); its other members have request zero at this bus. The
healthy stage retains only \(t\). In the faulty copy the zero flag
retains the mask population \(C \smallsetminus \{t\}\). Channels outside
\(C\) fail an earlier qualifier factor in both copies and cannot
reappear.

If \(j=b\), there is no further qualifier test and the final faulty set
is \(C\), which contains \(t\). Otherwise run the prefix-survivor
invariant of Section 3 on the suffix with initial population
\(C \smallsetminus \{t\}\). If this population is empty, all suffix flags are
zero and \(t\) qualifies. If it is nonempty, its lexicographically
maximal suffix channels qualify, and \(t\) qualifies exactly when it
covers all suffix flag one-bits. The faulty set is thus nonempty in
every case.

For converse realizability, set every request before bus \(j\) to zero.
For a set containing \(t\), enable that set and make \(t\) its only
requester at bus \(j\). For a nonempty set excluding \(t\), enable it
together with \(t\), make \(t\) the only requester at bus \(j\), and
make exactly the requested set request bus \(j+1\). Set every other
request to zero. These are the canonical realizations of Theorem 4.1
shifted to the specified stage. \ensuremath{\square}

The supplied-decoder decision rules consequently apply with the terminal
versus nonterminal stage distinction in place of the one-bus versus
multiple-bus distinction. The image statement ranges over all primary
inputs; fixing a prefix can restrict the candidate population. Native
recovery and proof export for this additional interface are separate
from the first-stage encoding contract of Appendix A.

\subsubsection{4.2. The pair image of a final-qualifier stuck-at
fault}\label{the-pair-image-of-a-final-qualifier-stuck-at-fault}

The fixed observation in Theorem 4.4 is one instance of a more general
pair description. Keep its fault location and active-low convention, but
allow supplied functions of the qualifier vector as observations.

\textbf{Theorem 4.6 (exact stuck-at pair image).} Fix channel \(t\) and
bus \(j\). The differing healthy/faulty eligible-set pairs are exactly

\begin{itemize}
\tightlist
\item
  \((K \cup \{t\}, K)\) for stuck value \(z=1\), for every \(K\)
  excluding \(t\);
\item
  \((K, K \cup \{t\})\) for stuck value \(z=0\), for every nonempty
  \(K\) excluding \(t\).
\end{itemize}

Each pair has a realization using requests only on bus \(j\).

\emph{Proof.} The fault changes only the occurrence of \(r_{tj}\) inside
the final qualifier. All selector flags and every other qualifier remain
healthy. Suppressing that occurrence can only remove \(t\); asserting it
can only add \(t\). In the latter case activation requires \(e_t=1\), so
the healthy enabled population is nonempty and has a maximal request
vector. Its eligible set is therefore nonempty. This proves necessity.

For \(z=1\), enable exactly \(K \cup \{t\}\) and give every enabled
channel a request on bus \(j\). The healthy set is \(K \cup \{t\}\), and
suppressing the target request in its final qualifier removes \(t\).
This includes empty \(K\). For \(z=0\), enable exactly \(K \cup \{t\}\),
give every member of \(K\) a request on bus \(j\), and give \(t\) no
request. The healthy set is \(K\); asserting the target occurrence adds
\(t\). In both constructions every other request is zero. \ensuremath{\square}

Write \(F_0(K)=F(\mathbf{1}_K)\) and
\(F_1(K)=F(\mathbf{1}_{K\cup\{t\}})\). Detection asks whether these
values differ for a common \(K\), with \(K\) nonempty for \(z=0\). This
simultaneous comparison replaces the fixed healthy reference of
Corollary 4.2. Section 7.1 identifies its complexity for guarded
decoders.

\subsection{5. Detection, P-completeness and constructive
witnesses}\label{detection-p-completeness-and-constructive-witnesses}

Corollary 4.2 reduces bridge detection to a comparison: the supplied
decoder must differ on some reachable faulty qualifier set from its
value on the target singleton. This section solves that comparison for
one decoder syntax, then shows that the resulting polynomial problem is
P-complete. The witness it returns is consumed by the model lifting in
Section 8.

A \emph{guarded decoder} is an acyclic graph generated by

\[
f\;::=\;0\;\mid\;h_i\;\mid\;\bigvee_j f_j\;\mid\;
\left(f\land\bigwedge_{j\in B}\neg h_j\right).
\]

Subgraphs may be shared within an output cone or between output cones,
and guards may overlap. Different output bits may also use disjoint
graphs.

\textbf{Algorithm 1 (DECIDE).}

\textbf{Input:} guarded decoders \(F_1,\ldots,F_q\) over \(n\) channels,
bus count \(b\), target \(t\), and drive \(d\). \textbf{Output:} SAT
with a detecting eligible set \(K\), or UNSAT.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.0700}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.9300}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Line
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Operation
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & If \(d=0\), return UNSAT. \\
2 & Set \(c_k\gets F_k(\mathbf{1}_{\{t\}})\) for every \(k\). \\
3 & For each channel \(i\ne t\), unless every \(c_k=1\): \\
4 & \(\quad K\gets\{i\}\) if \(b\ge2\), and \(K\gets\{i,t\}\) if
\(b=1\). \\
5 & \(\quad\)If some \(k\) has \(c_k=0\) and \(F_k(\mathbf{1}_K)=1\): \\
6 & \(\qquad\)Return SAT\((K)\). \\
7 & For each \(k\) with \(c_k=1\): \\
8 & \(\quad\)Form the dual-Horn system \(Z_k\) with the following
clauses. \\
9 & \(\quad\neg a_u\lor a_v\), for each child \(u\) of an OR node
\(v\). \\
10 & \(\quad\neg a_u\lor\bigvee_{j\in B}h_j\lor a_v\), for a guard node
\(v\) with child \(u\) and guards \(B\). \\
11 & \(\quad\neg a_{\mathrm{root}}\), \(\bigvee_i h_i\), and \(h_t\)
when \(b=1\). \\
12 & \(\quad\)At leaves use \(a_v=h_i\); at a constant-zero node use
\(\neg a_v\). \\
13 & \(\quad M\gets\operatorname{GREATEST\_MODEL}(Z_k)\), by linear-time
downward propagation. \\
14 & \(\quad\)If \(M\) exists, return SAT\((\{i:M(h_i)=1\})\). \\
15 & Return UNSAT. \\
\end{longtable}
}

The returned eligible set \(K\) is realized as a primary-input test by
Theorem 4.1. This subsequent step writes \(nb+n\) primary values;
lifting them to a full native-CNF model takes a topological pass.
Theorem 5.1 charges the additional output cost separately from the
decoder kernel.

\textbf{Theorem 5.1.} Algorithm 1 correctly decides detection and
constructs a detecting eligible set in \(O((n+q)G)\) time and \(O(G)\)
working space, where \(G\) counts decoder nodes, child, guard and output
incidences, and all \(n\) channel inputs. Writing the primary test input
or a full native-CNF model takes total time \(O(N+(n+q)G)\) and space
\(O(N+G)\), where \(N\) is the native encoded size.

\emph{Proof.} By Corollary 4.2 it suffices to decide, for each bit
\(k\), whether some reachable \(K\) has \(F_k(K) \ne  c_k\).

\emph{Bits with \(c_k = 0\).} If \(F_k(K) = 1\), follow a true child at
every OR and the live child through every guard. The path ends at a leaf
\(h_i\) whose guards all lie outside \(K\). The terminal cannot be the
target: otherwise the same path would already make the healthy target
singleton true. Then the set \(\{i\}\), or \(\{i, t\}\) when \(b = 1\),
is reachable and keeps the path true. Lines 3--6 test exactly these at
most \(n\) sets, and each evaluation serves all bits at once.

\emph{Bits with \(c_k = 1\).} Projected to \(h\), the models of \(Z_k\)
are exactly the reachable \(h\) with \(F_k(h) = 0\):

\begin{itemize}
\tightlist
\item
  Given such an \(h\), setting every \(a_v\) to the node's value
  satisfies \(Z_k\).
\item
  Conversely, if evaluation makes a node true, its activity variable is
  forced true by induction. A true root contradicts
  \(\neg a_{\mathrm{root}}\).
\end{itemize}

Each clause of \(Z_k\) has at most one negative literal, so \(Z_k\) is
dual-Horn. The greatest model therefore exists exactly when \(Z_k\) is
satisfiable, and it is computed in time linear in \(G\) {[}DG84{]}.

\emph{Cost.} At most \(n\) evaluations of the graph, plus at most \(q\)
fixed points. Reuse their working arrays. Realization writes \(nb+n\)
primary values; a topological pass lifts these to all native gate
variables in \(O(N)\) time. \ensuremath{\square}

\textbf{Proposition 5.2 (dual-Horn transfer).} For any dual-Horn CNF
\(H\) on \(x_1,\ldots ,x_m\), including unit and empty clauses, a
one-bus controller with channels \(t,s,1,\ldots ,m\), driver \(\{s\}\),
and guarded decoder of size \(O(m+\lvert H\rvert)\) has detecting
eligible sets exactly \(\{t,s\} \cup \{i:x_i=1\}\) for \(x\) satisfying
\(H\). Here \(\lvert H\rvert\) includes clause and literal counts.

\emph{Proof.} For \(C = \neg x_i \lor \bigvee_{j \in A} x_j\), use the
violation term \(V_C = h_i \land \bigwedge_{j \in A} \neg h_j\). For a
positive clause use \(V_C = h_t \land \bigwedge_{j \in A} \neg h_j\).
Set

\[
F_H=(h_t\land\neg h_s)\lor\bigvee_{C\in H}V_C.
\]

The healthy value is one. Every reachable faulty set has \(h_t=1\), on
which \(F_H=0\) is exactly \(h_s=1 \land H\). An empty positive clause
contributes \(h_t\), making detection impossible. Theorem 4.1 realizes
every permitted set, giving the claimed bijection. \ensuremath{\square}

For each healthy-one output, the greatest model in Algorithm 1 projects
to the inclusion-wise greatest detecting set for that output. Such a
greatest set exists because these detecting sets are closed under union:
if \(F(A)=F(B)=0\) but \(F(A\cup B)=1\), a true path on \(A\cup B\) has
its head in \(A\) or \(B\) and no guard in \(A\cup B\), so it is already
true on the set containing its head. The greatest set maximizes every
nonnegative linear weight on those sets. Minimum cardinality is a
different task, as the graph construction below shows. The sparse
implementation in Theorem 5.6 may return a smaller witness when an
unused channel suffices; its contract is to find a witness, not the
greatest one.

\textbf{Proposition 5.3 (P-completeness).} Detection on supplied guarded
representations is P-complete under deterministic logspace many-one
reductions, even for one bus, one driver and one healthy-one output that
is a guarded-term formula with at most two negative guards per term.
Here internal gates have fanout at most one; channel variables may occur
more than once.

\emph{Proof.} Membership follows from Theorem 5.1. Reduce the monotone
circuit value problem {[}Gol77; GHR95, Theorem 6.2.2{]}. Give each
circuit input and gate a variable and fix the input variables by units.
For \(z=x \land y\), impose \(\neg z \lor x\) and \(\neg z \lor y\); for
\(z=x \lor y\), impose \(\neg z \lor x \lor y\). Finally require the
output to be one. These clauses are dual-Horn. Every model is
componentwise at most the actual circuit evaluation, by topological
induction; the actual evaluation itself satisfies the gate constraints.
Thus this system is satisfiable exactly when the given circuit outputs
one.

Apply Proposition 5.2. Each violation term has at most two negative
guards. Use private internal gates for each term and an OR tree;
repeated channel leaves are permitted in a formula forest. Both
transformations have linear output size and can be emitted using
logarithmic counters and input scans. This proves logspace hardness. \ensuremath{\square}

This transfers classical P-completeness through the guarded
representation. A uniform parallel algorithm with polylogarithmic time
and polynomially many processors would imply \(\mathrm{P}=\mathrm{NC}\);
a deterministic logarithmic-space algorithm would imply
\(\mathrm{P}=\mathrm{L}\). The result excludes neither all parallel
speedups nor arbitrary sublinear working space. It gives no superlinear
sequential-time lower bound: a single healthy-one output takes one
linear-time dual-Horn pass.

\textbf{Theorem 5.4 (extension of eligibility assignments).} For a
drive-one controller with supplied guarded outputs, deciding whether an
arbitrary partial assignment \(\alpha\) to eligibility coordinates
extends to a detecting eligible set, and constructing one, takes
\(O((n+q)G)\) time and \(O(G)\) working words. Healthy output values are
still evaluated at \(\{t\}\).

\emph{Proof.} For one bus impose \(h_t=1\), rejecting \(\alpha\) if it
fixes \(h_t=0\). Let \(T\) be the fixed-true channels. A true path of
any healthy-zero output under an extension ends at a positive head
\(p\). Keeping \(T\) and that head, and clearing the other free
channels, preserves the path. Thus evaluate \(T\) and \(T \cup \{p\}\)
for every unfixed head; each pass serves all healthy-zero outputs. A
true guarded output guarantees nonemptiness, since the grammar evaluates
to zero when all channels are false.

For a healthy-one output, append both positive and negative fixed units
to its dual-Horn zero system, retaining the reachable-image constraints.
Units of either sign are dual-Horn. The greatest model exists exactly
when a reachable zero extends \(\alpha\). At most \(n+1\) graph
evaluations and \(q\) fixed points give the bound, reusing working
arrays. \ensuremath{\square}

This theorem constrains eligibility coordinates, not arbitrary physical
enable or request assignments. Native input lifting adds \(O(N)\).

\textbf{Corollary 5.5 (polynomial-delay enumeration).} All distinct
detecting eligible sets can be enumerated without repetition with delay
\(O(n(n+q)G)\) and \(O(G)\) working words, including initial search and
termination. Emitting a canonical primary input or native model adds
\(O(N)\) time and output storage per result.

\emph{Proof.} Traverse the binary prefix tree of eligibility assignments
in lexicographic order and prune a prefix exactly when Theorem 5.4
rejects it. Every nonempty surviving subtree contains a result. Between
successive results, at most \(O(n)\) prefixes and rejected siblings are
inspected. Store one mutable prefix and a linear stack. Results are
streamed; the bound excludes storage of a retained output list. This
enumerates eligible sets and their canonical realizations, not all
native-CNF models. \ensuremath{\square}

\textbf{Theorem 5.6 (formula forests).} If the guarded outputs form a
formula forest with no shared internal nodes, detection and an
eligible-set witness take \(O(G)\) time and working space. Channel
leaves may repeat. Native model construction adds \(O(N)\) time and
space.

\emph{Proof.} Evaluate the target singleton once. At a healthy-zero
root, a depth-first traversal keeps a counter for every guard on the
current root-to-leaf path. A leaf \(h_i\) supplies a witness exactly
when \(i\) is not blocked, and, for one bus, \(t\) is not blocked.
Increment and decrement the counters on entering and leaving each guard.
Each incidence is visited a constant number of times; the witness is
\(\{i\}\) or \(\{i,t\}\).

At a healthy-one root, build the dual-Horn system on its own cone. For
one bus, the target unit already ensures nonemptiness. For at least two
buses, mark the channel indices occurring as leaves or guards. Every
expression in the guarded grammar is zero when all its channel inputs
are zero, by structural induction. If a channel is unmarked, its
singleton therefore makes this entire formula zero. The first unmarked
index is found after scanning at most one more index than the number
marked. Otherwise all \(n\) indices occur in the cone, so the global
nonemptiness clause costs at most the cone size. Use sparse maps or a
single timestamp array to avoid \(n\) initialization steps per output.
Since internal cones are disjoint and repeated leaves are counted as
incidences, the total fixed-point work is \(O(G)\). \ensuremath{\square}

\subsection{6. Witnesses, representations and
width}\label{witnesses-representations-and-width}

Section 5 decides whether any detecting qualifier set exists. This
section keeps that decision procedure and changes the question. Minimum
cardinality, counting, and a compact representation of every detecting
input can be hard for the same decoders. The width bounds exhibit
tractable instances of unbounded treewidth and cut-width, so the
fixed-width conditions cited in Section 1 do not cover the whole family.
Section 7 uses the same sets for a different extension, the gate basis.

\subsubsection{6.1. Why explicit syntax
matters}\label{why-explicit-syntax-matters}

\textbf{Example 6.1 (why a simultaneous set is needed).} Take the cycle
decoder \(F = \bigvee_i (h_i \land \neg h_{i+1 \bmod n})\). Every proper
nonempty set gives output 1. The only nonempty zero set is all \(n\)
channels. The fixed point finds it in one linear pass. Tests restricted
to sets of cardinality below \(n\) cannot detect this fault. Since every
proper nonempty set gives the same output as the healthy set, adding
channels one at a time changes the output only at the last step.

\textbf{Proposition 6.2 (exponentially many critical sets).} For every
\(K \in R_{n,b,t}\) with \(K \ne  \{t\}\) there is an \(O(n)\)-node
guarded decoder \(F_K\) whose detecting inputs produce faulty eligible
set exactly \(K\). Take a cyclic successor map \(s\) on \(K\) and set

\[
F_K(h)=\bigvee_{i\in K}(h_i\land\neg h_{s(i)})\lor\bigvee_{j\notin K}h_j.
\]

For a singleton \(K\), omit its identically false cycle term.

Consequently, a list of test inputs that must work for every such
decoder without reading it needs at least \(2^{n-1} - 1\) entries
(\(b = 1\)) or \(2^n - 2\) entries (\(b \ge  2\)). Algorithm 1 reads the
decoder and recovers \(K\) in \(O(n)\).

\emph{Proof.} The unconditional terms exclude every channel outside
\(K\). Inside \(K\), a zero cycle term requires each selected channel's
successor to be selected, and the only nonempty successor-closed subset
is \(K\). Each test input produces a single eligible set, so it detects
at most one \(F_K\). \ensuremath{\square}

\textbf{Corollary 6.3 (adaptive query bound).} Suppose a decoder is
accessible only through queries of its value on eligible sets. On the
promise class consisting of the decoders \(F_K\) of Proposition 6.2 and
the undetectable decoder \(F_{\bot} = \bigvee_i h_i\), deterministic
detection needs at least \(M\) queries in the worst case, where
\(M=2^{n-1}-1\) for one bus and \(M=2^n-2\) otherwise. Randomized
detection with error at most \(1/3\) on every input needs \(\Omega(M)\)
queries in the worst case.

\emph{Proof.} Over nonempty sets, \(F_K\) differs from \(F_{\bot}\) only
at \(K\). All these decoders are zero on the empty set. On the answer
transcript for \(F_{\bot}\), an unqueried \(K\) remains
indistinguishable, proving the deterministic bound even for adaptive
queries. Put probability \(1/2\) on \(F_{\bot}\) and distribute the rest
uniformly over the \(M\) critical decoders. Every deterministic decision
tree making at most \(r\) queries has success probability at most
\(1/2+r/(2M)\): until it queries the hidden \(K\), it sees the
\(F_{\bot}\) transcript. Averaging over random coins gives
\(r \ge  M/3\) for error at most \(1/3\). This access model excludes
inspection of the syntax. \ensuremath{\square}

\subsubsection{6.2. Optimization, counting and
compilation}\label{optimization-counting-and-compilation}

\textbf{Proposition 6.4 (graph-cover representation).} Let \(J=(V,E)\)
be a finite simple graph with at least one edge. Take one bus, channels
\(V \cup \{t\}\), any vertex as the single driver, and the guarded
decoder

\[
F_J=\bigvee_{uv\in E}(h_t\land\neg h_u\land\neg h_v).
\]

The detecting eligible sets are exactly \(\{t\} \cup C\) for vertex
covers \(C\) of \(J\). The construction has size
\(O(\lvert V\rvert+\lvert E\rvert)\).

\emph{Proof.} The healthy value is one. On reachable sets \(h_t=1\), and
\(F_J=0\) is precisely \(\bigwedge_{uv \in E}(h_u \lor h_v)\). Theorem
4.1 realizes every such set. Each term has one live child and two
negative guards, so it belongs to the original grammar. Give each edge
term its own two-guard chain and combine the terms with a private OR
tree. No internal decoder node is shared; repeated channel leaves are
permitted. This gives a formula-forest decoder of the same asymptotic
size. \ensuremath{\square}

Figure 3 illustrates Proposition 6.4 on a triangle. Each uncovered edge
contributes a true guarded term; covering every edge makes the output
zero.

\pandocbounded{\includegraphics[keepaspectratio,alt={Triangle graph-cover decoder evaluated on three eligible sets}]{figures/graph-cover-transition.pdf}}

\emph{Figure 3. One bus, target \(t\), driver \(a\), and triangle graph
\(J\). The healthy output is one. For \(K=\{t\}\), \(\{t,a\}\), and
\(\{t,a,b\}\), the faulty outputs are respectively one, one, and zero.
Dashed edges are uncovered and contribute true terms; solid edges are
covered. Detection occurs precisely when \(K=\{t\} \cup C\) for a vertex
cover \(C\). The arrows compare chosen evaluations, not an algorithmic
search order. Choosing every graph vertex gives a detecting set; finding
a smallest one is a separate task.}

\textbf{Corollary 6.5 (minimum witnesses and counting).} Within the
guarded class, already with one bus, one driver and one output, deciding
whether there is a detecting set of size at most a supplied bound is
NP-complete. Counting distinct detecting eligible sets is \#P-complete
under polynomial-time Turing reductions.

\emph{Proof.} Proposition 6.4 gives the exact minimum \(1+\tau(J)\), so
a vertex-cover bound \(k\) becomes \(k+1\). The same construction is a
bijection for counting. Cardinality-bounded vertex cover is NP-complete
{[}Kar72{]}, and counting vertex covers is \#P-complete {[}PB83{]}, even
for bipartite graphs in the latter case. Membership follows by guessing
a set and checking reachability and decoder evaluation. The imported
counting hardness uses counting reductions; the transfer from a
particular graph to its controller preserves the count. \ensuremath{\square}

This counts eligible sets, equivalently their canonical inputs in
Theorem 4.1. It does not count all native-CNF models. In the activated
one-bus cofactor, a cover \(C\) has
\(2^{\lvert V\rvert-\lvert C\rvert}\) primary realizations because a
disabled non-target channel's request is free. The complete native gate
values are uniquely determined by the primary input and fault interface.

\textbf{Proposition 6.6 (maximum witnesses and healthy-zero counting).}
For one bus, one driver and one healthy-zero guarded output, the
threshold problem of finding a detecting eligible set of size at least a
supplied bound is NP-complete. Counting such eligible sets is
\#P-complete under polynomial-time Turing reductions, even with one
distinct positive head.

\emph{Proof.} For a graph \(J=(V,E)\), use channels \(V \cup \{t,s\}\),
target \(t\) and driver \(\{s\}\). Start at \(f_0=h_s\). For each edge
\(e_j=\{u,v\}\), append

\[
 f_j=(f_{j-1}\wedge\neg h_u)\vee(f_{j-1}\wedge\neg h_v).
\]

Store \(f_{j-1}\) once. Each new AND has only one live child, and the
total size is \(O(\lvert V\rvert+\lvert E\rvert)\). The resulting output
is \(h_s \land \bigwedge_{uv \in E}(\neg h_u \lor \neg h_v)\), with
healthy value zero. Detecting eligible sets are exactly
\(\{t,s\} \cup I\) for independent sets \(I\) of \(J\). Thus the maximum
is \(2+\alpha(J)\). Complementation transfers the vertex-cover decision
and counting hardness used in Corollary 6.5; membership follows by
checking a proposed eligible set. \ensuremath{\square}

For a single output the cardinality classification is therefore:

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Healthy value
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Minimum detecting-set cardinality
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Maximum detecting-set cardinality
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & Exactly 2 for one bus, 1 for at least two buses, when detectable &
NP-complete threshold problem \\
1 & NP-complete threshold problem & Polynomial: greatest zero model \\
\end{longtable}
}

For a detectable healthy-zero output, a true path remains true on its
positive head, together with the target for one bus. This proves the
upper bounds in the table. Nonemptiness gives the multi-bus lower bound;
the only reachable one-bus singleton is the healthy target singleton,
which does not detect. The minimum is undefined for an undetectable
output. Cardinality here counts eligible channels, not primary-input
Hamming weight.

Counting detecting eligible sets is \#P-complete for either healthy
value. The polynomial directions also optimize nonnegative channel
weights: shrinking to a positive support cannot increase weight, and the
greatest zero set maximizes it.

\textbf{Corollary 6.7 (maximum weight for formula forests).} For
supplied healthy-zero formula-forest outputs, a maximum
nonnegative-weight detecting set can be found with \(O(G)\) arithmetic
operations and \(O(G)\) working words, apart from the encoded-weight and
output costs.

\emph{Proof.} Traverse each leaf-occurrence path with a counter per
blocked channel, maintaining the weight of their union. A path ending at
\(h_i\) is feasible if it blocks neither \(i\) nor the forced target,
when present. Its best set contains every unblocked channel and has
weight \(W_{\mathrm{total}}-W_{\mathrm{blocked}}\). Each guard incidence
is entered and left once; weight changes occur only on counter
transitions to or from zero. Record the best leaf occurrence, then
reconstruct its path once, avoiding a copy of the whole blocked set at
every improvement. \ensuremath{\square}

\textbf{Theorem 6.8 (full native-model counting).} Counting satisfying
assignments of the complete native guarded bridge CNF is \#P-complete
under polynomial-time Turing reductions, already on the one-bus,
one-output graph-cover subfamily, without extra primary restrictions.

\emph{Proof.} Let \(m=\lvert V\rvert\) and assume \(J\) has an edge. Use
the drive-one construction of Proposition 6.4. For a vertex cover \(C\)
and an arbitrary bit vector \(\rho\) indexed by \(V\smallsetminus C\), set

\[
e_t=r_{t1}=1,\qquad
(e_v,r_{v1})=\begin{cases}(1,0),&v\in C,\\(0,\rho_v),&v\notin C.\end{cases}
\]

These inputs satisfy the drive interface and make \(P_1=1,P'_1=0\). The
healthy eligible set is \(\{t\}\) and the faulty set is
\(\{t\} \cup C\), so the graph-cover output differs. Conversely, every
detecting input has different first flags, since equal first flags
propagate equal outputs through the identical tails. The drive interface
then forces the target enable and request to one and every non-target
product \(e_v r_{v1}\) to zero. Its enabled non-target set must be a
cover, and its request values have exactly the displayed form. Thus
\((C,\rho)\) is in bijection with detecting primary inputs. Complete
native gate definitions give each such input a unique extension to all
internal variables (Section 2). Therefore the full count is

\[
 \#\operatorname{Mod}(\Phi_J)
 =\sum_{C\text{ cover}}2^{m-|C|}
 =\sum_{I\text{ independent}}2^{|I|}=P_J(2),
 \quad P_J(z)=\sum_{I\text{ independent}}z^{|I|}.
\]

Replace each vertex by \(r\) independent clones and each edge by all
edges between its two clone groups, obtaining \(J^{[r]}\). An
independent set of \(J^{[r]}\) is an independent set \(I\) of \(J\)
together with a nonempty set of clones for each vertex of \(I\). A
nonempty occupied group has total weight
\(\sum_{\varnothing\ne A\subseteq[r]}2^{\lvert A\rvert}=3^r-1\), so
\(P_{J^{[r]}}(2)=P_J(3^r-1)\). Native counting queries for
\(r=1,\ldots ,m+1\) give distinct evaluations of the
degree-at-most-\(m\) polynomial. Exact interpolation recovers
\(P_J(1)\), the number of independent sets and covers. Edgeless source
graphs are counted directly. Query graphs have \(O(m^2)\) vertices and
\(O(m^2 \lvert E\rvert)\) edges, and values and rational interpolation
intermediates have polynomial bit length. Membership in \#P follows by
guessing a complete CNF assignment and checking its clauses. \ensuremath{\square}

Eligible-set counts and native-model counts differ; this reduction
proves hardness despite their different multiplicities. It is a Turing
reduction, not a claim of a parsimonious native-model correspondence.

\textbf{Theorem 6.9 (DNNF and OBDD size).} There is an infinite one-bus,
one-output subfamily of the guarded native encoding with \(N=\Theta(n)\)
and formula-forest decoders, each term having one positive head and at
most two negative guards, for which the primary detection function and
the full native CNF each require DNNF size \(2^{\Omega(N)}\). Repeated
channel leaves are allowed. Every variable order also requires
exponentially many OBDD nodes.

\emph{Proof.} Use the bounded-degree vertex-expander graphs of
{[}BCMS15, Theorems 4--5{]}. Their graph CNFs
\(C_J(x)=\bigwedge_{uv \in E}(x_u \lor x_v)\) require
\(2^{\Omega(\lvert V\rvert)}\) DNNF size. In the controller of
Proposition 6.4 fix

\[
e_t=r_{t1}=1,\qquad r_{v1}=0\quad(v\in V).
\]

and leave \(e_v\) free. These settings satisfy the drive-one interface
and give \(P_1=1\), \(P'_1=0\), healthy set \(\{t\}\), and faulty set
\(\{t\} \cup \{v:e_v=1\}\). The detection cofactor is exactly
\(C_J(e)\). Conditioning cannot enlarge a DNNF. For the full native CNF,
condition in the same way and existentially forget gate and observation
variables. Forgetting preserves decomposability and does not increase
size: it distributes over OR, and over AND because the children's
variable sets are disjoint. The result again represents \(C_J\). This
proves both lower bounds. An OBDD has a linear-size translation to DNNF,
so the OBDD bound follows for every order. Use the private term chains
and OR tree of Proposition 6.4. Bounded degree preserves linear size,
and the same conditioning and projection apply. The one-bus circuit and
complete bounded-fan-in encoding have size
\(\Theta(\lvert V\rvert)=\Theta(n)\). The forest restriction applies to
the decoder, not to the complete physical circuit or its CNF interaction
graph. \ensuremath{\square}

DNNF size counts wires; for bounded fan-in this agrees with gate count
up to constant factors. The exponent uses the combinatorial encoded size
\(N\), not file bytes. Dense binary identifiers give bit length
\(L=\Theta(N \log N)\), and hence the corresponding bound is
\(2^{\Omega(L/\log L)}\). The expander lower bound is imported; the
physical restriction and exact projection above transfer it to this
family.

\subsubsection{6.3. Circuit width and syntactic
backdoors}\label{circuit-width-and-syntactic-backdoors}

\textbf{Proposition 6.10 (treewidth).} The primal and incidence graphs
of the native encoding contain a \(K_{n,b}\) minor, so their treewidth
is at least \(\min(n, b)\).

\emph{Proof.} Work inside one copy of the uncontracted native layout.
Write \(g_{ij}=\neg P_j \lor r_{ij}\). For channel \(i\), take the
outputs of its private qualifier-AND tree together with all its factor
variables \(g_{ij}\) as a branch set \(C_i\); the tree edges make this
set connected. Take \(D_j=\{P_j\}\) for each bus. These sets are
pairwise disjoint. The complete OR block for \(g_{ij}\) contains
\(g_{ij} \lor P_j\), so the primal graph has an edge from \(C_i\) to
\(D_j\) for every pair \((i,j)\).

In the incidence graph, connect each qualifier-tree output to its
non-primary child through the private binary clause of that AND gate.
Assign these clause vertices to \(C_i\). Also assign the distinct clause
vertex for \(g_{ij} \lor P_j\) to \(C_i\); it joins \(g_{ij}\) to the
bus branch \(D_j\). Thus the incidence branch sets are disjoint and
connected and have every required cross-edge. Explicit inverter wires,
if present instead of signed inputs, and their connecting definition
clauses can be absorbed into the corresponding bus branch. Contracting
the branch sets gives \(K_{n,b}\) in both graphs. The treewidth lower
bound follows. This argument uses the complete native layout before
simplification or elimination of native variables. \ensuremath{\square}

\textbf{Proposition 6.11 (linear width obstruction).} The subfamily in
Theorem 6.9 has an explicit native gate layout with treewidth and net
cut-width \(\Omega(N)\). For every partition of its gates into blocks
having at most \(K\) input signals, if the undirected block graph has
treewidth \(w\), then \(K(w+1)=\Omega(N)\).

\emph{Proof.} Orient the edges arbitrarily. For every oriented edge
\(v\to u\), create private gates \(a_{vu}=h_t \land \neg h_v\) and
\(d_{vu}=a_{vu} \land \neg h_u\). A private binary OR tree joins the
edge terms. No internal decoder gate is shared; channel leaves may
repeat. For each \(v\), let \(B_v\) contain its faulty qualifier \(h_v\)
and all its outgoing gates \(a_{vu},d_{vu}\). Signed negative inputs
require no additional inverter gates. These sets are disjoint and
connected through \(h_v\); each connection from \(h_u\) to \(d_{vu}\)
gives the required edge between \(B_u\) and \(B_v\). Hence \(J\) is a
minor. Each gate of \(B_v\) is reachable from the primary enable \(e_v\)
along a path of signals belonging only to \(v\), first through the
channel's private qualifier tree and then through its private edge term.
Each edge contributes two guards, so bounded degree preserves linear
total size.

A bounded-degree vertex expander on \(m\) vertices has treewidth
\(\Omega(m)\). To see this, remove a balanced-separator bag of a tree
decomposition. If the bag is small, components of size at most \(m/2\)
can be grouped into a set of size between \(m/4\) and \(m/2\); all its
outside neighbors lie in the bag, so vertex expansion forces a
linear-size bag. If the bag is already large, the conclusion holds
directly. The minor therefore gives the circuit treewidth bound.
Complete gate clauses also give the corresponding native primal-graph
minor; binary output-to-input clauses supply the subdivided edges for an
incidence-graph minor.

For net cut-width, retain the vertices in \(\bigcup_v B_v\), and delete
entire shared target and selector nets before restricting the remaining
nets. Deleting just a shared net's producer would leave a large
hyperedge. The retained two-section graph still has the \(J\) minor. If
\(D\) bounds the degree of \(J\), each retained net has at most \(D+3\)
vertices. Under every ordering, each vertex counted by vertex separation
belongs to a crossing net; therefore
\(\operatorname{pathwidth}\le (D+3)\operatorname{cut\text{-}width}\)
{[}Kin92{]}. Net/vertex deletion does not increase cut-width, proving
the linear bound for the full circuit.

Finally, a block with at most \(K\) inputs meets at most \(K\) of the
\(B_v\): follow the \(v\)-owned path from primary \(e_v\) to a gate in
that block and take its first entering signal. Primary signals count as
block inputs. Different \(v\) give distinct input signals. Replace every
bag of a block-graph decomposition by the vertices whose \(B_v\) meets a
block in that bag. The blocks meeting a connected branch set \(B_v\)
form a connected subgraph of the block graph. Their bag subtrees have a
connected union, because adjacent blocks occur together in a bag. Thus
the replacement bags satisfy the running-intersection property for
\(v\). Each edge of \(J\) has endpoints in the same block or in adjacent
blocks, so a replacement bag covers it. The resulting decomposition of
\(J\) has bags of size at most \(K(w+1)\). Thus
\(\operatorname{tw}(J)+1 \le  K(w+1)\). Since \(N=\Theta(m)\), all
bounds follow. \ensuremath{\square}

These are bounds for the specified gate layout and encoding, not for all
equivalent representations or for the running times of {[}CAB90, Fuj90,
PCK99{]}. They exclude every fixed \((K,w)\) and logarithmic cut-width
bound while detection remains linear after role recovery on this
single-output, healthy-one subfamily. The explicit grid comparison used
by the timing panel is given in the structural companion {[}Sha26S{]}.

The native CNF also contains a simple obstruction to small syntactic
backdoors. For a CNF class \(C\), a \emph{strong backdoor} is a variable
set \(B\) such that every assignment to \(B\), followed only by deleting
satisfied clauses and false assigned literals, leaves a formula in
\(C\). A \emph{deletion backdoor} is a set whose literals can be removed
from every clause to leave a formula in \(C\). Here the base classes are
purely syntactic: the presence of an empty clause does not excuse other
clauses from their class conditions {[}DGS14, OSS24{]}.

\textbf{Proposition 6.12 (syntactic backdoors).} Every strong or
deletion backdoor of the native complete-gate encoding into Horn,
renamable Horn, or 2-CNF has size at least \(b\).

\emph{Proof.} The complete encoding of \(x \oplus y \oplus z = c\)
consists of four ternary clauses. Any complementation of its three
variables merely switches between two parities of clause-sign patterns.
One contains the all-positive clause; the other contains three clauses
with two positive literals. Thus the block is never renamable Horn, and
it is not 2-CNF.

Fix one healthy channel and take its mask XOR at each bus. The three
variables in each block are the bus flag, its local complemented
contribution, and a fresh mask output. In the native encoding these
\(b\) triples are pairwise disjoint. If a backdoor \(B\) misses one
triple, all four clauses of that block survive unchanged under every
assignment to \(B\) or deletion of the \(B\)-literals. No renaming of
the whole residual formula can make this subformula Horn. A backdoor
must therefore hit every triple, requiring at least \(b\) variables. The
Horn and 2-CNF claims follow from the same obstruction. \ensuremath{\square}

This comparison concerns the complete blocks retained by the native
encoding. Taking \(n=b\) makes both the treewidth and these backdoor
sizes unbounded while the family remains polynomially decidable.
Propagation, algebraic rewriting, and richer backdoor measures can
exploit other constraints; their running times are not bounded below by
this argument.

\subsection{7. Gate-basis and live-conjunction
boundaries}\label{gate-basis-and-live-conjunction-boundaries}

The algorithm in Section 5 allows disjunction and conjunction of one
computed child with negative channel guards. This section classifies
detection when a conjunction may also have two computed children. The
original guarded syntax remains the polynomial case already proved; the
lower bounds below apply only after those conjunctions are added.

\textbf{Theorem 7.1 (NP-completeness).} If the grammar allows an
unbounded number of binary ANDs with two live children, detection is
NP-complete, even with \(b = 1\), a one-channel driver set, and one
output bit.

\emph{Proof.} Reduce from 3-SAT. Use channels \(t\), a marker \(s\), and
\(z_1,\ldots,z_k\), with \(s\) as the single driver. The marker makes
the healthy value zero, because \(s\) is not eligible in the healthy set
\(\{t\}\).

\begin{itemize}
\tightlist
\item
  Translate a positive literal \(z_j\) as \(h_{z_j}\).
\item
  Translate \(\neg z_j\) as the guarded term \(h_t \land \neg h_{z_j}\).
\item
  Join the literals of each clause with OR, and the clauses with the new
  ANDs, giving \(\Phi\). Observe \(F = h_s \land \Phi\).
\end{itemize}

The healthy value is \(F(\{t\}) = 0\). Every reachable faulty set
contains \(t\), so each translated literal takes its literal's value. A
detecting set therefore exists exactly when \(\phi\) is satisfiable, as
witnessed by \(\{t,s\}\cup\{\text{true variables}\}\). Membership in NP
is immediate. \ensuremath{\square}

Figure 4 shows the reduction on three clauses. Changing \(z\) from zero
to one satisfies the second clause while preserving the other two, and
the added live-AND gates propagate this change to the output.

\pandocbounded{\includegraphics[keepaspectratio,alt={Three-clause 3-SAT translation with values before and after changing z}]{figures/3sat-live-and-transition.pdf}}

\emph{Figure 4. Translation of
\((x \lor \neg y \lor z) \land (\neg x \lor y \lor z) \land
(x \lor y \lor \neg z)\) from Theorem 7.1, with one bus and drive one.
Blue operations belong to the original guarded grammar; orange gates
conjoin two live children. Each annotation compares \(K_0=\{t,s,x\}\)
with \(K_1=\{t,s,x,z\}\). The healthy set \(\{t\}\) has output zero;
\(K_1\) has output one and detects the fault. The NP-completeness
theorem concerns the extension allowing an unbounded number of the
orange gates.}

\textbf{Lemma 7.2 (bounded positive support).} Extend the guarded
grammar by \(k\) distinct binary live-AND nodes in the whole DAG. If an
output is true on an eligible set \(K\), it is true on some subset of
\(K\) of size at most \(k+1\). If \(K\) contains the target, adjoining
the target to that subset preserves truth and gives a reachable set of
size at most \(k+2\).

\emph{Proof.} In the true subgraph rooted at the output, choose one true
child at each OR, the live child at each guard, and both children at
each AND. Choose the same child whenever a shared OR is encountered.
Every internal node has outdegree one, except at most \(k\) nodes of
outdegree two. If there are \(I\) internal nodes and \(l\) distinct
leaves, connectedness gives \(I+l-1\le\text{number of edges}\le I+k\),
hence \(l \le  k+1\). A true leaf is a channel. Retain just these
channels from \(K\): all chosen positive leaves stay true and every
chosen negative guard remains satisfied. Adjoining \(t\) is safe when
\(t\) was already in \(K\). \ensuremath{\square}

\textbf{Lemma 7.3 (guarded expansion).} At each binary live AND of a
decoder \(F\), select one of its two children and replace the node by
that child. Writing \(F_\sigma\) for the resulting guarded DAG, with one
consistent choice per shared node, one has
\(F = \bigwedge_\sigma F_\sigma\) pointwise. At most \(2^k\) choices are
needed, where \(k\) counts the live ANDs in its cone.

\emph{Proof.} All surrounding operations are monotone in their live
children, so removing either child of a conjunction gives
\(F \le  F_\sigma\). For a fixed channel assignment, choose a false
child at every false AND and either child at every true AND, using
values in the original DAG. Topological induction shows that this choice
preserves every node value. Thus some \(F_\sigma\) equals \(F\) on that
assignment, proving the identity. \ensuremath{\square}

\textbf{Theorem 7.4 (bounded live conjunction).} Put
\(B_k(n)=\sum_{j=0}^{\min(k+1,n)}\binom{n}{j}\). For supplied decoder
DAGs with at most \(k\) additional binary live ANDs, detection and an
eligible-set witness can be found in

\[
O\bigl((B_k(n)+q2^k)G\bigr)\text{ time},\qquad O(G)\text{ working space}.
\]

Writing and lifting a native model adds \(O(N)\) time and space. For
each fixed \(k\) this is polynomial; for \(k=1\) the time is
\(O((n^2+q)G+N)\) including lifting. The parameterized bound is XP in
\(k\). The branch for healthy-one outputs alone has time \(O(q 2^k G)\)
and is FPT in \(k\).

\emph{Proof.} For healthy-zero outputs, enumerate the nonempty supports
of size at most \(k+1\). For one bus, adjoin \(t\), including the empty
support as a candidate. Each evaluation checks all relevant outputs
simultaneously. Lemma 7.2 proves completeness. For a healthy-one output,
Lemma 7.3 says that some reachable zero of \(F\) exists exactly when
some guarded expansion has a reachable zero. Test these expansions with
Algorithm 1's dual-Horn branch. Generate one support or expansion at a
time and reuse the working arrays. The model realization of Theorem 4.1
is unchanged. \ensuremath{\square}

Thus one extra live AND does not yield the hardness of Theorem 7.1. The
extension is an algorithm for a supplied decoder representation;
Appendix A's native recognition guarantee concerns the original guarded
grammar.

\textbf{Theorem 7.5 (typed gate-basis dichotomy).} Let \(B\) be a fixed
subset of the following three operations: OR of live children, binary
AND of two live children, and a negative channel guard
\(f \land \neg h_i\). Let \(D(B)\) contain all finite acyclic decoder
DAGs made from zero and positive channel leaves using operations in
\(B\), with unrestricted sharing and repeated input occurrences.
Detection on supplied \(D(B)\) representations is polynomial for every
proper subset \(B\), and NP-complete when all three operations are
available. The hard case already has one bus, one driver and one output.

\emph{Proof.} Multi-channel guards are chains of single-channel guards,
so their admission makes no difference to the classification.

\begin{itemize}
\tightlist
\item
  \textbf{No live AND.} This is the guarded class of Theorem 5.1.
\item
  \textbf{No negative guard.} Every output is monotone. A healthy-zero
  output has a reachable one exactly when its value on the full channel
  set is one. A healthy-one output has a reachable zero exactly when it
  is zero on a minimal reachable set: \(\{t\}\) for one bus, or one of
  the singletons for at least two buses. Evaluate these at most \(n+1\)
  sets for all outputs in \(O(nG)\) time.
\item
  \textbf{No OR.} Every output is zero or one conjunction of positive
  and negative channel literals. Compute these literal sets by
  topological union, marking a node zero if a child is zero or both
  signs of a channel occur. This takes \(O(nG)\) time and space. To find
  a reachable one, retain all positive literals and the forced target
  and reject any negative conflict. If no channel has been selected, add
  one channel that does not occur negatively; if every channel does, no
  reachable one exists. To find a reachable zero, falsify one conjunct
  while obeying the target/nonemptiness condition. These tests are
  polynomial for all outputs.
\end{itemize}

Every proper subset omits an operation and is covered by one of these
cases. Theorem 7.1 supplies NP-hardness for the full basis; evaluating a
guessed reachable set proves membership in NP. \ensuremath{\square}

The negative input of a guard is a channel literal, not an arbitrary
subdecoder. The theorem classifies eight syntax languages. It does not
classify every further graph restriction of the full language, or assign
hardness to individual inputs containing all three gate types.

\textbf{Theorem 7.6 (live-AND parameter hardness).} Detection for
supplied decoders with \(k\) binary live ANDs is W{[}1{]}-hard
parameterized by \(k\), even with one healthy-zero output, one bus and
one driver. This holds when every internal gate has fanout at most one,
every guard has one negative channel literal, and the live ANDs form a
binary tree joining guarded subformulas.

\emph{Proof.} Let a graph \(J=(V,E)\) have a partition into \(r \ge  2\)
nonempty color classes \(V_1,\ldots ,V_r\). Multicolored Clique asks for
a clique containing exactly one vertex of each class. Use channels
\(V \cup \{t\}\) and one bus. For \(v \in V_i\), set

\[
\begin{aligned}
B_v&=(V_i\smallsetminus\{v\})\cup\{u\in V\smallsetminus V_i:uv\notin E\},\\
T_v&=h_v\land\bigwedge_{u\in B_v}\neg h_u,\\
A_i&=\bigvee_{v\in V_i}T_v,\\
F_J&=\bigwedge_{i=1}^r A_i.
\end{aligned}
\]

Each \(T_v\) is guarded; binary OR trees build the \(A_i\). A binary
tree joining their roots uses exactly \(k=r-1\) live ANDs. Use separate
internal gates for each term, so internal fanout is at most one.
Negative guards can be implemented one literal at a time. The decoder
has size \(O(\lvert V\rvert^2)\).

The healthy value \(F_J(\{t\})\) is zero. Suppose \(F_J(K)=1\). For each
class choose a true term \(T_v\). Its same-class guards exclude every
other vertex of that class from \(K\); its other guards exclude all its
nonneighbors. Consequently \(K \smallsetminus \{t\}\) contains exactly one
vertex per class and these vertices form a clique. Conversely, every
such clique \(C\) makes all its chosen terms true on \(\{t\} \cup C\).
By Theorem 4.1 these sets are reachable. Thus the detecting eligible
sets are in bijection with multicolored cliques. Any vertex may serve as
the single driver, whose enable can be one while its first request is
zero.

For completeness, ordinary \(r\)-Clique reduces to this colored problem
by making \(r\) copies of the input vertex set. Vertices in distinct
copies are adjacent exactly when their original vertices are adjacent.
The graph is simple, so a colored clique cannot reuse an original
vertex. The construction preserves \(r\), and \(k=r-1\) is a
parameter-preserving reduction from the W{[}1{]}-complete Clique
problem. \ensuremath{\square}

In this construction every detecting set has exactly \(k+2\) channels
including the target. Every true set needs \(k+1\) vertex channels. Thus
the positive-support and target-adjoining bounds of Lemma 7.2 are
attained. In particular, internal gate sharing and guards with multiple
negative inputs are unnecessary for the parameterized hardness. Repeated
channel occurrences across different terms remain essential to this
construction.

\textbf{Corollary 7.7 (conditional exponent lower bound).} Unless
\(\mathrm{FPT}=\mathrm{W}[1]\), the full problem of Theorem 7.4 has no
FPT algorithm in \(k\). Under ETH it has no algorithm of time
\(f(k)G^{o(k)}\) for any computable \(f\). The latter bound also holds
with the size \(N\) of a complete native controller encoding in place of
\(G\), even when its circuit roles are supplied.

\emph{Proof.} The first assertion follows from Theorem 7.6. For an
\(r\)-Clique instance on \(p\) vertices, its colored graph has \(rp\)
vertices and the decoder has size \(G=O(r^2 p^2)\). With one bus the
complete native encoding also has \(N=O(r^2 p^2)\). A hypothetical
algorithm of either stated form, including the polynomial construction
cost, would solve Clique in \(f'(r)p^{o(r)}\) time. Under ETH, not every
SNP problem admits a subexponential algorithm, so {[}CHKX06, Theorem
5.5{]}, with the polynomial encoding-length conversion stated in Section
2, excludes this Clique algorithm. \ensuremath{\square}

The corollary rules out a sublinear dependence on \(k\) in the
polynomial exponent under ETH. It does not establish the optimal
constant in that exponent. Its lower bound concerns the live-AND
extension; it supplies no quadratic or cubic lower bound for decision in
the original guarded class. Fine-grained bounds for the original guarded
class are treated in the guarded-reachability companion {[}Sha26B{]}
under their own named hypotheses.

\subsubsection{7.1. A fault-model boundary inside the guarded
grammar}\label{a-fault-model-boundary-inside-the-guarded-grammar}

The preceding results vary the decoder gates while keeping the
first-stage bridge interface fixed. The exact pair image in Theorem 4.6
permits a second comparison: retain the guarded grammar and change the
fault to the specified final-qualifier occurrence. Here a witness must
make one cofactor true and the other false on the same non-target
channel set.

\textbf{Theorem 7.8 (stuck-at detection on guarded DAGs).} For either
fixed stuck value, detection of a final-qualifier stuck-at fault by a
supplied guarded DAG is NP-complete, even with one bus and one observed
output. No conjunction of two computed children is required.

\emph{Proof.} Membership in NP follows by guessing a primary input and
evaluating the controller and decoder. For hardness, let \(\phi\) be a
3-SAT formula on variables \(x_1,\ldots ,x_m\). Introduce channels
\(t,s\) and pairs \(p_i,q_i\). Replace each positive source literal by
\(p_i\) and each negative literal by \(q_i\), and append all positive
pair clauses \(p_i \lor q_i\). Call the resulting clause list \(C\).
Construct

\[
\begin{aligned}
A&=\bigvee_{C\text{ in the list}}\left(h_s\land\bigwedge_{u\in C}\neg h_u\right),\\
B_0&=h_s,\\
B_i&=(B_{i-1}\land\neg h_{p_i})\lor(B_{i-1}\land\neg h_{q_i}),\\
F&=A\lor(B_m\land\neg h_t).
\end{aligned}
\]

The two uses of \(B_{i-1}\) share a node. Every gate is allowed by the
guarded grammar, and the size is linear in the source variable and
literal counts. Induction gives
\(B_m = h_s \land \bigwedge_i (\neg h_{p_i} \lor \neg h_{q_i})\). The
two target cofactors are \(F_0=A \lor B_m\) and \(F_1=A\). They differ
precisely when \(B_m=1\) and \(A=0\).

The first condition requires \(s\) and forbids selecting both channels
of any pair. Given \(s\), the second requires at least one of each pair
and at least one translated literal of every source clause. Thus the
detecting sets choose exactly one channel per source variable and encode
precisely the satisfying assignments of \(\phi\), with \(s\) included.
Conversely each satisfying assignment gives such a set. It is nonempty,
so Theorem 4.6 realizes the discrepancy with one bus for either stuck
value. \ensuremath{\square}

The reduction uses the target only in one negative guard. Its source
formula is encoded in the simultaneous truth and falsity conditions;
either condition alone admits the guarded reasoning used in Section 5.

\textbf{Theorem 7.9 (path-parameter algorithm and unshared formulas).}
For a single supplied guarded output with \(P\) structural root-to-leaf
paths, final-qualifier stuck-at detection has an exact algorithm taking
\(O((P+1)G)\) time and \(O(G)\) working words. For an output formula
forest with no shared internal gates and total counted size \(G\),
detection takes \(O(G^2)\) time and \(O(G)\) working words. Writing a
physical test adds \(O(nb)\) time; constructing a complete native model
adds \(O(N)\).

\emph{Proof.} Search the two directions \(F_v(K)=1\), \(F_{1-v}(K)=0\),
for \(v=0,1\). Build the one-way dual-Horn zero encoding of Algorithm 1
(lines 8--12) for the opposite copy, require its root false, and fix its
target to \(1-v\). For stuck value zero add the nonemptiness clause
\(\bigvee_{i \ne  t} h_i\).

Every true evaluation of the first copy has a supporting path: choose
one true OR child and retain the live child at each guard. Enumerate
such structural paths with the target fixed to \(v\). A target guard
kills a path when \(v=1\) and disappears when \(v=0\). A target leaf is
false when \(v=0\); when \(v=1\) it is a constant-true terminal and
supplies no head unit to the opposite copy. A non-target leaf supplies a
positive head unit. Every non-target path guard supplies a negative
unit. Reject paths whose head is also guarded.

Append these path units to the opposite zero system and compute its
greatest model. All clauses remain dual-Horn. A consistent model
supplies a common set \(K\) making the path true and the opposite
cofactor false. Conversely any detecting \(K\) has a true support path
in one direction, and its actual opposite-copy gate values extend it to
a model of that path's zero system. Testing all paths in both directions
is therefore sound and complete. Theorem 4.6 lifts any returned \(K\) to
a physical test.

Each path test costs \(O(G)\). A depth-first traversal with reversible
guard counts streams paths without retaining all guard sets, using
\(O(G)\) working words and \(O((P+1)G)\) total work. In an unshared
formula each path ends at a distinct leaf occurrence. For a forest, the
total number of paths and outputs is \(O(G)\). Process the outputs
sequentially, retaining at most one zero system and path state; each
test costs at most \(O(G)\). This gives the asserted total time and
space. \ensuremath{\square}

For a single direction only the true cofactor's path count enters: the
opposite cofactor may remain an arbitrary shared DAG. Both directions
must still be resolved to conclude undetectability. Appendix D gives
counterexamples to immediate shortcuts and a second algorithm whose
parameter is the number and width of multi-positive zero-system clauses.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Fault and supplied decoder & Detection complexity \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
First-stage bridge; guarded DAG & \(O((n+q)G)\) (Theorem 5.1) \\
First-stage bridge; formula forest & \(O(G)\) (Theorem 5.6) \\
Final-qualifier stuck-at; guarded DAG & NP-complete (Theorem 7.8) \\
Final-qualifier stuck-at; formula forest & \(O(G^2)\) (Theorem 7.9) \\
\end{longtable}
}

The table concerns the specified Boolean interfaces and qualifier
observations. It does not classify arbitrary physical bridge or stuck-at
faults elsewhere in a circuit.

\subsection{8. Native encodings and independent answer
certificates}\label{native-encodings-and-independent-answer-certificates}

The guarded algorithm in Section 5 receives the selector roles and the
decoder. To apply it to an unannotated CNF, the implementation must
establish that the clauses describe this guarded family. The live-AND
extension of Section 7 remains a separate supplied-DAG algorithm.
Checking a supplied description of those roles and discovering the roles
are separate tasks; a worst-case discovery bound remains open. Appendix
A gives a recognition contract for exposed complete gate blocks,
including the physical recurrences, shared primary inputs, drive
interface, paired outputs and exact auxiliary projection. Every input
clause must be accounted for. Failure to recover or verify a permitted
representation returns \texttt{OUTSIDE} (or implementation status
\texttt{OPEN}). These statuses mean that no representation was verified;
they establish neither nonmembership nor unsatisfiability.

For a recovered SAT member, the eligible-set witness lifts by Theorem
4.1 to a primary test. Topological evaluation supplies the functional
gate values. The bridge and observation projection records supply any
private auxiliary extensions. Inverse alias transport gives an
assignment to the original variables, and every original clause is then
checked. Standard SAT solvers also return models with this
interpretation on a complete native encoding. The family algorithm
supplies the explicit semantic route to the witness.

For an UNSAT member of the guarded family's specified native encoding,
Theorem B.1 gives an ordinary DAG-resolution refutation with \(O(N^3)\)
inferences and no extension variables. Its proof first derives the
selector image inside the native clauses, then compiles the guarded
decision argument. The implementation emits the derivation and an
independent checker replays it. Appendix B states the exact encoding,
local derivation rules, inference bound and executable contract. The
\(O(N^3)\) bound counts inferences, not the byte size or wall time of
the compiler.

An optional-activity observation uses auxiliary activity variables whose
assertion requires a corresponding output discrepancy; a requirement
circuit selects the activities that must hold. These variables need not
be functional gate outputs. The optional-activity observation theorem
(Theorem B.2) extends the proof bound over a native physical core, with
a separate wrapper term. Its full general implementation remains open.
The accompanying formalization contains an independent supplied-record
checker: an accepted complete record establishes the recovered family
projection of the exact original indexed CNF and provides model lifting.
Discovering such a record and proving total discovery costs are separate
obligations. Section 13 states the formalization coverage and remaining
integration boundaries.

Proof-producing CDCL already supports independently checkable UNSAT
certificates {[}WHH14{]}, and resolution simulation results relate it to
the native upper bound {[}PD11{]}. The specific result here is a
guaranteed polynomial proof-generation schedule for the stated family.
It supplies no lower bound on the runtime of CDCL or other general SAT
solvers.

\subsection{9. Experiments}\label{experiments}

The measurements compare a Python family implementation, including role
recovery, with general SAT solvers on retained generated inputs. They
validate executable behavior and document cost; the uniform complexity
claims follow from the proofs. Appendix C records the exhaustive small
checks, reduction checks and certificate controls.

\textbf{Timed decoder families.} The scaling panel uses drive one,
target \(t=1\) and the single driver \(s=2\). With channel labels
\(1,\ldots ,n\), its decoders are

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Label
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Decoder
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
cycle & \(\bigvee_{i=1}^n (h_i \land \neg h_{i+1})\), with
\(h_{n+1}=h_1\) \\
chain & \(h_n \lor \bigvee_{i=1}^{n-1} (h_i \land \neg h_{i+1})\) \\
all-OR & \(\bigvee_{i=1}^n h_i\) \\
grid &
\((h_t \land \neg h_s) \lor \bigvee_{uv \in E, u \in L} (h_u \land \neg h_v)\) \\
\end{longtable}
}

For the grid, \(n=k^2+2\); the grid channels are \(v(a,b)=3+ak+b\) for
\(0\le a,b<k\). The edge set \(E\) joins cells at Manhattan distance
one, without wraparound, and \(L\) consists of cells with even \(a+b\).
Each edge contributes one term, directed from its even endpoint to its
odd endpoint. The cycle, chain and all-OR cases use \(n=8,16,32,64,128\)
with one and three buses; the grid cases use \(k=3,4,6,8,11\) with one
bus.

All four decoders have healthy value one; the panel does not measure the
healthy-zero support-search branch of Algorithm 1. The cycle is zero on
a nonempty eligible set exactly when every channel is eligible. The
chain and all-OR decoders are zero only on the unreachable empty set,
while the grid decoder is zero on the reachable set \(\{t,s\}\). Thus
the cycle and grid cases are SAT, and the chain and all-OR cases are
UNSAT.

\textbf{Scaling against CDCL.} We generated native controllers at
growing sizes. The cycle decoders are SAT; the chain and all-OR decoders
are UNSAT; the grid subfamily is SAT. Each input is given, as a bare CNF
file, to:

\begin{itemize}
\tightlist
\item
  the native recognition route of Algorithm 2
  (\texttt{recognize\_hidden\_priority.solve});
\item
  MiniSat 2.2;
\item
  Glucose 4;
\item
  iterated failed-literal unit propagation, returning UNSAT on
  contradiction and UNDECIDED at a fixed point. It has no SAT-output
  rule. This baseline is not an implementation of FIRE, which also
  propagates unobservability and records fault-specific requirements
  {[}IA96{]}.
\end{itemize}

All three decision solvers agree with the theorem on all 35 inputs: 15
SAT and 20 UNSAT. Every returned SAT model is checked against every
input clause. Probing refutes 10 inputs and leaves 25 undecided. The
per-mode time limit is 60 s; no run times out.

Each mode runs once per input in a fresh child process, under Python
3.11.9 and PySAT 1.9.dev15 on macOS 15.4.1, ARM64. The measured child
timer includes imports, input parsing, solver setup, model checks and
the family route's temporary report I/O. It excludes interpreter startup
and input generation. These are single-run elapsed times, not repeated
measurements of solver kernels. Recognition uses the native route; this
experiment does not time the compact fallback. The generated CNFs,
hashes and environment metadata are retained with the results. A
representative subset is shown:

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1034}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1379}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1379}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1034}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1379}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1379}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1379}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1034}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Decoder (answer)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Buses
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Channels
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Variables / clauses
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Native family route
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
MiniSat
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Glucose
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Probing
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
cycle (SAT) & 1 & 8 & 158 / 428 & 0.03 s & 0.01 s & 0.01 s &
undecided \\
cycle (SAT) & 1 & 32 & 614 / 1,628 & 0.12 s & 0.01 s & 0.01 s &
undecided \\
cycle (SAT) & 1 & 128 & 2,438 / 6,428 & 1.33 s & 0.01 s & 0.01 s &
undecided \\
cycle (SAT) & 3 & 8 & 418 / 1,158 & 0.05 s & 0.01 s & 0.01 s &
undecided \\
cycle (SAT) & 3 & 32 & 1,642 / 4,518 & 0.30 s & 0.02 s & 0.01 s &
undecided \\
cycle (SAT) & 3 & 128 & 6,538 / 17,958 & 3.75 s & 0.19 s & 0.14 s &
undecided \\
chain (UNSAT) & 1 & 8 & 156 / 422 & 0.03 s & 0.01 s & 0.01 s &
refutes \\
chain (UNSAT) & 1 & 32 & 612 / 1,622 & 0.12 s & 0.01 s & 0.01 s &
refutes \\
chain (UNSAT) & 1 & 128 & 2,436 / 6,422 & 1.35 s & 0.01 s & 0.01 s &
refutes \\
chain (UNSAT) & 3 & 8 & 416 / 1,152 & 0.05 s & 0.01 s & 0.01 s &
undecided \\
chain (UNSAT) & 3 & 32 & 1,640 / 4,512 & 0.30 s & 0.02 s & 0.02 s &
undecided \\
chain (UNSAT) & 3 & 128 & 6,536 / 17,952 & 3.73 s & 0.18 s & 0.16 s &
undecided \\
all-OR (UNSAT) & 1 & 8 & 142 / 380 & 0.03 s & 0.01 s & 0.01 s &
refutes \\
all-OR (UNSAT) & 1 & 32 & 550 / 1,436 & 0.10 s & 0.01 s & 0.01 s &
refutes \\
all-OR (UNSAT) & 1 & 128 & 2,182 / 5,660 & 1.13 s & 0.01 s & 0.01 s &
refutes \\
all-OR (UNSAT) & 3 & 8 & 402 / 1,110 & 0.05 s & 0.01 s & 0.01 s &
undecided \\
all-OR (UNSAT) & 3 & 32 & 1,578 / 4,326 & 0.29 s & 0.02 s & 0.02 s &
undecided \\
all-OR (UNSAT) & 3 & 128 & 6,282 / 17,190 & 3.54 s & 0.13 s & 0.14 s &
undecided \\
grid (SAT) & 1 & 11 & 223 / 602 & 0.04 s & 0.01 s & 0.01 s &
undecided \\
grid (SAT) & 1 & 38 & 820 / 2,204 & 0.18 s & 0.01 s & 0.01 s &
undecided \\
grid (SAT) & 1 & 123 & 2,735 / 7,354 & 1.52 s & 0.02 s & 0.01 s &
undecided \\
\end{longtable}
}

\textbf{Reading the table.}

\begin{itemize}
\tightlist
\item
  \textbf{Native family route.} It decides every input and constructs a
  model whenever one exists. Its Python time includes recognition and
  reaches 3.75 s. This finite panel establishes no average-case or
  asymptotic exponent.
\item
  \textbf{CDCL.} MiniSat and Glucose are faster on every input, at most
  0.2 s. Theorem B.1 gives short proofs for UNSAT instances of the
  specified guarded native encoding; it does not predict a solver's
  search time or explain performance on SAT instances. The scaling
  harness records answers and statistics, not resolution traces.
\item
  \textbf{Probing.} It refutes only the one-bus UNSAT inputs. It cannot
  establish SAT.
\end{itemize}

The experiment establishes correctness on the retained finite panel and
an end-to-end runtime comparison. The polynomial guarantees come from
the structural proofs. This panel does not measure the separate
extension kernels, and it does not separate parsing, discovery, decision
and lifting costs or report repeated timing distributions.

\textbf{Graph-cover expanders.} A second panel uses Proposition 6.4 with
the Margulis--Gabber--Galil construction {[}HLW06, Construction 8.1,
Theorem 8.2{]}. For modulus \(a\), its vertices are \(\mathbb{Z}_a^2\);
each \((x,y)\) is joined to \((x+2y,y)\), \((x+2y+1,y)\), \((x,y+2x)\),
and \((x,y+2x+1)\), with undirected edges and arithmetic modulo \(a\).
We delete loops and merge parallel edges before making the graph-cover
controller. The resulting simple graphs retain every external vertex
neighbourhood and have maximum degree eight. The multigraph spectral
bound gives at least \((8-5\sqrt{2})\lvert S\rvert/2\) crossing edges
when \(\lvert S\rvert\) is at most half the vertices. Each outside
vertex receives at most eight such edges, so the simple graph has vertex
expansion at least \((8-5\sqrt{2})/16\). These inputs therefore belong
to a uniform bounded-degree expander family.

We use all six moduli \(3,4,5,6,8,10\), giving 9 through 100 graph
vertices and one extra target channel. All controllers have one bus,
drive one, a single driver, and no auxiliary Horn chain. Every input is
SAT. Three fresh, sequential processes per method and size run under the
environment above, with a 10-second wall limit per worker and a rotating
method order. No run times out. Inputs and all Python sources are
retained with hashes.

The decision methods receive the native CNF. RC2 {[}IMS19{]} minimizes
the number of true faulty qualifiers on that same CNF by giving each
negative qualifier a unit-weight soft clause. A second RC2 run receives
the exact projected vertex-cover formula, with hard clauses
\(h_u \lor h_v\) and soft clauses \(\neg h_v\); one is added to its
optimum for the target. Both use Glucose3 as their SAT oracle. This
compares two formulations of the same minimum-eligible-set objective.
Each returned native model is checked against every clause. All six
optimum values also pass a separate MiniSat check that no smaller cover
exists, and each minimum cover lifts to a clause-checked native model.
These optimum cross-checks use a second solver; they do not export
lower-bound proof certificates.

The table gives medians in seconds, including imports, parsing, solver
setup, decision or optimization, and witness checking. Interpreter
startup, input generation, and the separate optimum cross-check are
excluded. Raw repetitions and their minima and maxima are in the
retained summary.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0968}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1290}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1290}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Graph vertices
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Native variables / clauses
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Native family decision
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
MiniSat
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Glucose
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
RC2 minimum, native CNF
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
RC2 minimum, graph formula
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Minimum eligible size
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
9 & 225 / 644 & 0.0376 & 0.0099 & 0.0099 & 0.0129 & 0.0099 & 7 \\
16 & 418 / 1,195 & 0.0699 & 0.0108 & 0.0113 & 0.0141 & 0.0097 & 11 \\
25 & 673 / 1,924 & 0.1332 & 0.0123 & 0.0132 & 0.0173 & 0.0101 & 18 \\
36 & 988 / 2,825 & 0.2392 & 0.0133 & 0.0136 & 0.0227 & 0.0106 & 25 \\
64 & 1,804 / 5,161 & 0.6615 & 0.0176 & 0.0182 & 0.1807 & 0.0126 & 44 \\
100 & 2,870 / 8,215 & 1.5580 & 0.0235 & 0.0243 & 1.8598 & 0.1459 & 67 \\
\end{longtable}
}

CDCL remains faster than the native family route on this panel. Minimum
witness solving becomes more expensive at the larger sizes, especially
on the native encoding, while all instances still finish within the
limit. Neither this finite growth nor the NP-hardness theorem implies
exponential runtime on this particular sequence. Corollary 6.5
establishes hardness over arbitrary embedded graphs; it does not
establish optimization hardness for the fixed Margulis--Gabber--Galil
sequence. The representation lower bound applies uniformly to its
growing expander controllers by Theorem 6.9.

\subsection{10. Related work and
attribution}\label{related-work-and-attribution}

The comparisons are separated by the circuit, the decision procedure,
and the tasks that remain hard after the reachable sets are known. Each
citation is used for the theorem named with it.

\begin{itemize}
\item
  \textbf{Origin of the instances and encoding.} The SATLIB SSA and BF
  files were generated by Nemesis {[}Lar92{]}, using the bridge-fault
  model of {[}FL91{]}. We analyze their compact CNFs and use complete
  Tseitin gate blocks for the native generalized family.
\item
  \textbf{The c432 model.} The architecture comes from the reverse
  engineering in {[}HYH99{]}, which {[}HH95{]} used for high-level test
  generation of the fixed circuit. We extend the qualifier recurrence to
  every \(n\) and \(b\). The reachable-set theorem applies to that
  qualifier vector, before the channel encoder.
\item
  \textbf{Tractable test-generation classes.} We compare against
  {[}IS75, FT82, Fuj90, CAB90, PCK99{]} in Sections 6--7. The original
  guarded controller result uses its semantic image; the circuit-width
  obstructions concern the specified native layout.
\item
  \textbf{Untestability identification.} FIRE {[}IA96{]} and related
  implication methods are sound but incomplete. Algorithm 1 is complete
  for the grammar.
\item
  \textbf{Regular structures.} C-testability of iterative arrays
  {[}Fri73{]} and the CAM priority-encoder test {[}Li05{]} bound
  test-set size for different devices and questions.
\item
  \textbf{Horn tools.} The fixed point is {[}DG84{]}. More precisely,
  for a guarded decoder \(F\), the transformation
  \(H(x)=\neg F(\neg x_1,\ldots,\neg x_n)\) is Horn-NNF {[}Ima21{]}. OR
  nodes become conjunctions, while a guarded child becomes its
  transformed child disjoined with negative channel literals. Each
  disjunction has at most one nonnegative disjunct. This syntax
  connection does not assert a polynomial-size clausal expansion on the
  original variables.

  The direct union-closure argument behind the greatest-zero-set
  construction follows Proposition 5.2.
\item
  \textbf{Backdoors.} Proposition 6.12 uses static syntactic classes.
  Dynamic sub-solvers {[}DGS14{]} and backdoor DNFs {[}OSS24{]}
  distinguish other measures of distance from tractability; the
  proposition supplies no runtime comparison with them.
\item
  \textbf{Optimization and compilation.} Vertex-cover decision and
  counting hardness are classical {[}Kar72, PB83{]}. Theorem 6.9 imports
  the expander-CNF DNNF lower bound {[}BCMS15{]}. Proposition 6.4 embeds
  the graph relation into a physically realizable controller image; the
  restriction and projection justify applying those results to both
  primary detection and native CNF.
\item
  \textbf{Proof complexity.} The resolution simulation in {[}PD11{]}
  applies to Theorem B.1's native bridge encoding. Proof-producing CDCL
  solvers already support independent UNSAT checking, for example
  through DRAT {[}WHH14{]}. Their SAT models also give primary-input
  tests for the complete native encoding. The family-specific result
  here is the semantic construction and its guaranteed polynomial native
  proof-generation schedule. The DNNF-hard controllers are satisfiable
  and concern representation of all models, so their bound is compatible
  with short refutations of UNSAT native members.
\item
  \textbf{Parameterized lower bounds.} Clique hardness and its ETH-based
  exponent lower bound are classical {[}CHKX06{]}. Theorem 7.6 transfers
  them through an exact eligible-set bijection using \(r-1\) live ANDs,
  single negative guards and no shared internal gates. Theorem 7.5 is a
  classification of the three typed operations used here, rather than a
  classification of arbitrary Boolean constraint languages.
\end{itemize}

Proposition 5.3 is a transfer of monotone circuit-value P-completeness
{[}Gol77; GHR95, Theorem 6.2.2{]}. Proposition 6.6 transfers
independent-set optimization and counting, and Theorem 6.8 uses clone
interpolation to handle native-model multiplicities. The extension
oracle and prefix enumeration specialize standard self-reduction. These
are applications to the controller representation; the general source
hardness and algorithmic methods are classical.

The stuck-at reduction of Theorem 7.8 specializes classical SAT hardness
to the exact pair image, with shared guarded gates and one target guard.
Theorem 7.9 combines support paths with the classical dual-Horn
algorithm; Theorem D.2 uses elementary clause strengthening and
implication-graph reachability. These supplied-structure results have
separate scope from the first-stage native proof compiler.

The central contribution is the size-uniform description of the
reachable qualifier sets, together with its composition with decision,
test lifting, and native refutation. The graph-cover restriction gives
the task and representation boundaries for those same sets. The
literature search is bounded: priority for the exact reachable-set
theorem, the controller embeddings and these structural
characterizations remains unestablished.

\subsection{11. Limitations and open
problems}\label{limitations-and-open-problems}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Fault model.} The native recognition and proof contract
  concerns the first-stage bridge of Section 3. Proposition 4.5 covers a
  specified stage-local bridge with unrestricted primary inputs. Theorem
  4.6 covers only the final-qualifier request occurrence, and Theorems
  7.8--7.9 use supplied guarded decoders. Their general CNF recovery and
  proof export are not established. Other physical bridges, enable-wire
  faults and decoder faults require separate image characterizations.
\item
  \textbf{Recognition.} The supplied-record checker verifies the exposed
  representation and exact projection contract of Appendix A. Discovery
  completeness on an explicit syntactic input class and total worst-case
  discovery time and space bounds remain open. Equivalent CNF rewrites
  can defeat recovery. The cubic raw-interface candidate count does not
  settle these obligations; every original clause and any restriction on
  primary inputs must still be accounted for.
\item
  \textbf{Proof translation.} Theorem B.2 covers optional-activity
  observations over a native physical core. Translation for every
  accepted compact physical encoding, and full implementation of the
  general wrapper theorem, remain open. Formula-forest and bounded-AND
  kernels operate on supplied DAGs and are separate from CNF recognition
  and native proof export for the original grammar.
\item
  \textbf{Engineering comparisons.} The reported family implementation
  is slower than MiniSat and Glucose on the generated decision panels.
  The measurements do not isolate recognition cost or establish an
  asymptotic solver comparison. The scaling and expander panels exercise
  healthy-one outputs; healthy-zero SAT and UNSAT cases and
  phase-separated costs need their own timing panel. Direct comparisons
  with FIRE and recursive learning have not been reported.
\item
  \textbf{Tighter family bounds.} The native \(O(N^3)\) resolution bound
  may admit improvements. A total discovery bound must first be
  established for the recognition procedure. The live-AND ETH bound
  controls the order of dependence on \(k\) in the exponent, not its
  optimal constant. Neither result supplies an unconditional
  superpolynomial time lower bound.
\end{enumerate}

\subsection{12. Conclusion}\label{conclusion}

The controller recurrence admits an exact description of its reachable
qualifier sets, and every set in that description has an explicit
primary input. Composing these sets with guarded decoders gives
constructive polynomial detection. The native resolution construction
explains why unsatisfiable members of the specified functional encoding
have short proofs, while optimization, counting and representation tasks
can remain hard on the same architecture. The exact stuck-at pair image
marks a further boundary: a supplied shared guarded decoder gives an
NP-complete problem, while an unshared formula forest remains
polynomial. The observation interface and encoding contract determine
which conclusions apply; formal and experimental coverage is specified
separately below.

\subsection{13. Reproducibility}\label{reproducibility}

The source archive on \href{https://doi.org/10.5281/zenodo.23400056}{Zenodo} contains this manuscript, four vector
figures, a finite-check supplement for the fault-model extensions, and
an amendment verification supplement. Their READMEs give replay commands
and coverage. The finite checks establish reported finite behavior;
uniform statements are proved in the manuscript.

\textbf{Registered Lean formalizations.} Eight Palomar entries record
selected Lean statements at immutable source commits. Their theorem
names, hypotheses, definition implementations and verification evidence
are specified by the versioned records below. The scope column
summarizes those selections; it does not identify every manuscript
statement with a selected declaration.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Record
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Selected formal scope
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
{[}Sha26a{]} & Exact first-stage bridge images, observation equivalence,
nonemptiness obstruction and a specified qualifier-only stuck-at
classification \\
{[}Sha26b{]} & Supplied guarded-DAG detection correctness and
completeness, constrained extensions and native cold-detector
execution \\
{[}Sha26c{]} & Canonical enumeration, iterator and streaming execution,
emitted witnesses and selected delay and storage bounds \\
{[}Sha26d{]} & Formula-forest execution and attained nonnegative-weight
maxima for healthy-zero observations \\
{[}Sha26e{]} & Dual-Horn and vertex-cover embeddings, counted decoder
size and detecting eligible-set counts \\
{[}Sha26f{]} & Critical sets, test-list and query bounds, source
recovery, native width and backdoor bounds; cover-layout width under the
selected hypotheses \\
{[}Sha26g{]} & Bounded-support and selector expansion,
bounded-conjunction and proper-basis execution, with selected XP and
healthy-one FPT inequalities \\
{[}Sha26h{]} & Ordinary-resolution construction for native encodings and
supported observation wrappers, with inference and derived-literal
storage bounds \\
\end{longtable}
}

Each entry verifies its selected formal statements at its recorded
commit. The workspace correspondence table below separately records
which complete statements of this manuscript have an accepted
paper-to-Lean match. Registry verification does not extend that
correspondence automatically, and companion source declarations are not
additional selected registry targets.

\textbf{Formalization coverage.} The workspace coverage map records
statement-level acceptance separately from acceptance of component
tasks. The following table accounts for all 41 numbered items using this
paper's numbering.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Recorded coverage
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Statements
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Statement-level acceptance (6) & 4.1, 4.2, 4.3, 4.4, 6.3, 6.4 \\
All directly listed component tasks accepted; whole-statement
correspondence not certified (19) & 5.1, 5.2, 5.4, 5.5, 5.6, 6.1, 6.2,
6.7, 6.10, 6.12, 7.2, 7.3, 7.4, A.1, A.2, A.3, A.4, B.1, B.2 \\
Required component tasks incomplete; source-level full statements (10) &
5.3, 6.5, 6.6, 6.8, 6.9, 6.11, 7.1, 7.5, 7.6, 7.7 \\
Source proofs without recorded formal coverage (6) & 4.5, 4.6, 7.8, 7.9,
D.1, D.2 \\
\end{longtable}
}

The amendment supplement contains a snapshot of the workspace
correspondence records. Acceptance of a component checks its stated
contract; a full paper statement additionally requires matching its
hypotheses, conclusion and resource bounds. No P-, NP-, or
\#P-completeness, W{[}1{]}-hardness, ETH consequence or DNNF lower bound
is claimed as formally verified.

The public Lean sources and selected verification evidence are available
at the immutable commits linked by the Palomar records above. This
archive does not include the separate Lean repository, the Python native
compiler and answer checker, or a complete reproduction package for the
timing panels. The formal Lean selections and the reported Python
experiments are distinct artifacts.

The amendment supplement reconstructs the canonical manuscript from its
pinned baseline and 40 declared replacements. It checks the declared
changed blocks, recorded coverage and preservation of all 41 numbered
statement/proof blocks in this deposit source. It checks document
integrity, not mathematical proofs or Lean execution.

\subsection{Appendix A. Recognition from exposed CNF
encodings}\label{appendix-a.-recognition-from-exposed-cnf-encodings}

\textbf{Algorithm 2 (RECOGNIZE-AND-DECIDE)} receives only a CNF file.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Enumerate at most \(O(N^3)\) raw bridge-interface candidates, as
  counted below. Check that their bounded signed blocks project exactly
  to \(U = 1-d, D = d, W = d\).
\item
  Recover the functional circuit from complete local gate blocks,
  orienting each producer along the DAG. The unique-producer route fixes
  AND/OR outputs first, then orients each XOR by its sole variable not
  among those outputs. Infer roots as variables with no producer and
  check acyclicity. For a route admitting alternative producers, verify
  the descendant condition of Lemma A.4 on the recovered DAG itself.
\item
  Recognize the selector chain:

  \begin{itemize}
  \tightlist
  \item
    the first flag is an OR of disjoint two-primary products;
  \item
    each later stage is the unique continuation by one fresh request per
    channel.
  \end{itemize}

  Then check both copies against the physical XOR recurrence and the
  qualifiers.
\item
  Normalize the paired observed expressions to a common guarded decoder.
\item
  Project the remaining auxiliary clauses (Theorem A.1). They must
  reduce to the single requirement that the observed outputs differ.
\item
  For a candidate passing all representation checks, run Algorithm 1.
  Return its decision, lifting any detecting set to a full model checked
  against every original clause.
\item
  If every candidate fails the representation checks, return
  \texttt{OUTSIDE} (or implementation status \texttt{OPEN}): no
  representation was verified. Neither status certifies nonmembership or
  unsatisfiability.
\end{enumerate}

\textbf{Accepted representation.} The native route requires complete
exposed gate blocks. Primary inputs are not candidate outputs; each XOR
block has exactly one variable not produced by an AND/OR block, its
output. The selector continuation and final qualifier expressions must
be recoverable from their factor footprints, and paired outputs must
normalize to the same guarded DAG. Private residual auxiliaries have,
after a consistent polarity choice, Horn pure clauses and only negative
auxiliary occurrences in signal attachments. Their least-model
projection must consist of units requiring the detected output
discrepancy. The optional-activity grammar of Theorem A.2 instead
supplies checked constant extensions. All clauses must belong to
recovered definitions or the verified projection; no unexplained
constraints may remain. These are sufficient representation conditions,
not a recognizer for arbitrary equivalent CNFs.

The complete local templates are the blocks of Section 2, their signed
variants and bounded truth-table compositions. A local table is accepted
only after every row agrees with its defining clause block. A selector
role map labels distinct free roots as the enables and requests and
matches both copies to every displayed recurrence in Section 3. It also
records the target, the disjoint driver and remaining-channel sets, and
the bridge cofactor. Unused roots may serve only as private projection
auxiliaries; an additional restriction on a primary input is not
admitted.

\textbf{Permitted normalization.} Expression nodes are interned after
constant evaluation, associative/commutative flattening of AND/OR,
duplicate removal, complement-pair simplification, and cancellation of
repeated XOR operands modulo two. OR is represented by De Morgan
complementation when convenient. Disjoint factoring of a bounded-support
truth table is allowed only when all its rows verify the proposed
factors. The decoder parser accepts the grammar in Section 5 and
requires identical canonical node descriptions on the two sides after
qualifiers have been replaced by corresponding channel atoms. Equality
under these operations is a sufficient acceptance test; arbitrary
Boolean equivalence is not invoked.

\textbf{Representation-certificate contract.} A checkable recovery
record contains the following data, all indexed to the original clause
list:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The interface clause IDs, signed alias substitutions and their
  defining clauses, and the exact bounded projection table relative to
  the retained driver definitions, including both directions of the
  extension property.
\item
  The gate output/input map, defining clause IDs and local truth tables,
  a topological order, and the inferred roots. If a producer has an
  alternative, list its inputs and check that at least one is a proper
  descendant of the output in this recovered order's DAG. This makes
  Lemma A.4's premise checkable without an external intended circuit.
\item
  The selector/qualifier role map and the paired decoder normalization
  described above, with the bounded factor identities used in matching.
\item
  The auxiliary polarity choice and projection evidence. For negative
  Horn attachments, supply the least auxiliary model and its propagation
  reasons. For optional activities, supply the tree and the constant
  extensions of Theorem A.2. The general semantic condition in Theorem
  A.1 is not itself a polynomial certificate for arbitrary definitions.
\item
  A clause-coverage table. Every original clause must be a verified
  gate, interface or auxiliary clause, or become a tautology under a
  justified alias substitution. Retain every duplicate clause ID. Reject
  a record with any unexplained clause or unproved transformation.
\end{enumerate}

To justify the negative-Horn projection in item 4, orient the private
auxiliaries so that their pure clauses are Horn and every signal-bearing
attachment has only negative auxiliary literals. Let \(L\) be the least
model of the pure clauses. In an attachment, if all its auxiliary
premises belong to \(L\), its signal clause is necessary in every
extension. Otherwise \(L\) satisfies the attachment independently of the
signals. Hence these necessary signal clauses are exactly the
existential projection. Verify that the resulting clauses require the
accepted output discrepancy.

Replaying these checks proves equisatisfiability with the recovered
controller and its exact observation condition. Algorithm 1 therefore
justifies an UNSAT answer as well as a SAT answer. Checking a single
returned SAT model is a separate, weaker validation. The implementation
records recovered roles, projection data and clause coverage and checks
models. The certified entry point additionally exports a model or an
ordinary-resolution refutation and checks it against the original CNF
(Appendix B). This certifies the SAT/UNSAT answer without trusting role
recovery. The formalized supplied-record checker separately validates
complete representation payloads, including original clause identities,
family projection and model lifting. This soundness statement consumes a
supplied record; it is not a completeness theorem for the discovery
procedure. The accepted representation conditions are those stated
above.

\textbf{Theorem A.1 (observation projection).} Let \(D(Z, X)\) be
acyclic gate definitions. Let \(H(A, X)\) be the remaining clauses, with
private auxiliaries \(A\), activity literals \(s_i\) over \(A\), and
guarded observations

\[
s_i\to(u_i\oplus v_i).
\]

Suppose two conditions hold for a set \(J\) of these observations.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The auxiliary-only clauses together with \(\{\neg s_i : i \in J\}\)
  have a unit-propagation contradiction.
\item
  For each \(i \in J\) and each unequal orientation of \((u_i, v_i)\),
  either the orientation contradicts \(D\), or there is a constant
  assignment \(a_{i,\mathrm{orientation}}\) to all of \(A\) such that
  \textbf{every} assignment to \(Z,X\) satisfying \(D\) and that
  orientation satisfies \(H(a_{i,\mathrm{orientation}},X)\).
\end{enumerate}

Then
\(D\models\bigl[(\exists A\,H)\leftrightarrow\bigvee_{i\in J}(u_i\oplus v_i)\bigr]\).

\emph{Proof.} By (1), any model makes some accepted activity true, and
its guard clauses force the discrepancy. Conversely, a realized
discrepancy cannot contradict \(D\), so (2) supplies an extension. \ensuremath{\square}

The next grammar makes both conditions structural. Its connectivity
graph can be arbitrarily complicated because its internal activities can
all remain inactive; the requirement to observe a discrepancy is carried
by a separate tree.

\textbf{Theorem A.2 (optional activities).} In the setting of Theorem
A.1, partition the auxiliaries into internal activities \(a_v\),
observed activities \(s_1,\ldots ,s_r\) with \(r \ge  1\), and
requirement-tree variables. After one consistent choice of auxiliary
polarity, let \(H\) consist exactly of the following clauses:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Discrepancy guards \(a_v \to  (u_v \oplus v_v)\) and
  \(s_i \to  (u_i \oplus v_i)\), each encoded by its two clauses.
\item
  Clauses
  \(\neg a_v\lor\bigl(\text{disjunction of positive auxiliary literals}\bigr)\lor C(X)\),
  where \(C(X)\) is any clause on signal literals and may be empty. In
  particular, connectivity clauses
  \(\neg a_v \lor \bigvee_{w \in S} a_w\) are allowed without
  restrictions on cycles, shared successors, or overlapping successor
  sets.
\item
  A rooted binary requirement tree whose leaves are exactly the distinct
  observed activities, whose internal nodes are fresh auxiliary
  variables, and whose clauses are
  \(\neg p\lor\mathrm{child}_1\lor\mathrm{child}_2\), together with the
  positive root unit. For one observation the root may be that leaf.
\end{enumerate}

Then, at every size,

\[
D\models\left[(\exists A\,H)\leftrightarrow\bigvee_{i=1}^r(u_i\oplus v_i)\right].
\]

A realizing assignment to the auxiliaries can be constructed in time
linear in their representation size once a discrepant observed pair is
known.

\emph{Proof.} If all observed activities are false, unit propagation
forces each requirement-tree node false from its children, contradicting
the root unit. This establishes condition 1 of Theorem A.1.

For condition 2, choose one discrepant observed pair. Set every internal
activity false, set its observed leaf and the path to the root true, and
set all other observed leaves and off-path tree nodes false. Every
clause of type 2 is satisfied by its negative internal premise. Each
active tree node has an active child, and the only active discrepancy
guard is true by the chosen unequal pair. The assignment is independent
of every other signal value, so it is a constant extension under either
unequal orientation. The construction visits each auxiliary and tree
edge at most a constant number of times. \ensuremath{\square}

\textbf{Corollary A.3 (selected observations).} For any nonempty
\(J \subseteq \{1,\ldots ,r\}\), append the clause
\(\bigvee_{i \in J} s_i\) to the grammar of Theorem A.2 and retain all
its clauses. Its exact projection is
\(\bigvee_{i \in J} (u_i \oplus v_i)\).

\emph{Proof.} The added clause and guards force a discrepancy in \(J\).
Conversely, the extension in Theorem A.2 for a discrepant pair in \(J\)
satisfies the added clause as well. It imposes no equality on unobserved
signal pairs. \ensuremath{\square}

Theorem A.2 allows arbitrary numbers of activities and edges. Requiring
an internal fault-site activity to become true or to traverse a full
path would change its hypotheses. For composition with Algorithm 2, the
added clauses must also preserve the exposed selector and qualifier
recovery conditions.

\textbf{Lemma A.4 (producer recovery).} Suppose the candidate producers
contain the intended acyclic producer for every non-root signal and none
for a root. Suppose every alternative producer for a signal depends on a
proper descendant of that signal in the intended DAG. Starting with the
roots, repeatedly select any candidate whose inputs are known and whose
output is unknown. This recovers all intended producers, independently
of the candidate iteration order.

\emph{Proof.} Maintain that known signals contain all their intended
ancestors and were computed by their intended producers. An alternative
for an unknown signal cannot be ready: its known descendant would
already require that signal to be known. Selecting an intended producer
preserves the invariant. If any signal remains unknown, the earliest
unknown signal in a topological order has a ready intended producer.
Thus the process terminates with the entire DAG recovered. \ensuremath{\square}

\textbf{Raw-interface candidate count.} Fix an absolute constant maximum
clause width \(w\), let \(M\) count input clause occurrences, and let
\(g\) be the number of extracted raw gates. Each distinct clause and
head produces at most one gate, so \(g\le wM\). The pairing routine
emits each unordered gate pair at most once, with at most \(w-1\)
common-input choices per pair. A yielded record has three distinct
absolute variables for \(U,W,D\): signed alias relaxation cannot
separate literals of the same variable. Thus at most one
vertex-biconnected alias block can contain all three. Indeed, two
distinct maximal vertex-biconnected blocks share at most one vertex; if
they shared two, their union would remain connected after any
single-vertex deletion and would form one block. Finally there are at
most \(g\) driver choices. Clones are collected deterministically, and
final deduplication can only reduce the count. The number of yielded
records is therefore at most

\[
(w-1)\binom{g}{2}g=O(M^3)=O(N^3).
\]

This argument assumes the alias graph's vertex-biconnected decomposition
and consistent signed aliases; inconsistent aliases are rejected. It is
a count of yielded candidates, not a bound on the time spent scanning
failed candidates, rebuilding aliases or constructing each record.

\textbf{Discovery scope.} The implementation restricts local gate
supports to five inputs and normalized bridge interfaces to ten
variables, rejecting candidates exceeding these limits. These are
independent representation restrictions. Discovery uses exposed gate
pairs, alias blocks, bounded local tables and selector-factor matches.
The native and compact routes use different recovery promises. The
compact fallback checks at most three buses; increasing this limit
exposes a \(2^{2b}\) local-table factor, while the growing-bus route
uses native factor footprints.

No complete worst-case discovery-time or space bound is established
here. Such a bound requires a schedule accounting for all searches,
intermediate representations and failed candidates, together with a
precise syntactic class on which discovery is complete. The
supplied-record checker proves correctness of accepted records,
including exact projection and model lifting; it does not supply that
discovery theorem. Condition 2 of Theorem A.1 uses explicit projection
evidence, not a general test for arbitrary Boolean definitions. Variable
renaming, checked signed aliases and permutations are supported;
arbitrary equivalent rewrites may prevent recovery.

\textbf{Transfer to the SATLIB anchor.} On the compact
\texttt{bf0432-007} encoding, the implementation recovers channel roles
and selector recurrences without source names. It abstracts 20 paired
guarded signal functions: eight standalone qualifier pairs, eight
intermediate guarded expressions and four decoder sinks. The observation
projection selects seven discrepancies: four guarded decoder pairs and
three bus-flag discrepancies.

The signed observation table below is in normalized alias coordinates.
For decoder pairs, swapping the listed pair and complementing both
entries gives the healthy and faulty instances of the same guarded
function. Bus rows identify equality of pair-XOR functions; they do not
identify the individual literals with historical PA/PB/PC wires. Bus
numbers in this table are one-based.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}rll@{}}
\toprule\noalign{}
Activity literal & Signed pair & Observed function \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
56 & \((-57, -55)\) & Guarded decoder, replay DAG root 11 \\
53 & \((-54, -52)\) & Guarded decoder, replay DAG root 15 \\
50 & \((-51, -49)\) & Guarded decoder, replay DAG root 17 \\
47 & \((-48, -46)\) & Guarded decoder, replay DAG root 18 \\
44 & \((-45, -43)\) & Bus-3 healthy/faulty flag discrepancy \\
41 & \((-42, -40)\) & Bus-2 healthy/faulty flag discrepancy \\
38 & \((-39, -37)\) & Bus-1 healthy/faulty flag discrepancy \\
\end{longtable}
}

The implementation handles bus discrepancies directly and applies
Algorithm 1 when the observation interface contains only the guarded
decoder pairs. The full anchor therefore uses the combined
bus-or-decoder route. The main image-based detection theorem retains its
qualifier-only observation hypothesis.

The signed map and its decoder DAG are retained with the exact CNF hash
\nolinkurl{ff22b8c5c381229a7ec7ff2f8d93afc7219a73034c4180b056b8a5594af1a75a}.
The replay accounts for all 3,668 clauses and returns UNSAT for the
fixed drive-zero anchor. Independent SAT checks of the recovered
functional definitions and residual clauses verify 65 projection
implications, exclude three impossible orientations and refute the
all-observations-equal necessity miter. These projection checks omit the
bridge-interface constraints. They establish the finite anchor
projection, not a uniform discovery-cost theorem.

A separate cofactor-congruence simplifier also refutes it directly. For
\texttt{ssa0432-003}, an analogous recognizer applies Theorem 4.4. Its
current exposed representation guarantee requires exactly three buses
and \(n \ge  2\); the semantic classification of Theorem 4.4 holds at
every stated \(n,b\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Appendix B. Native resolution bounds and proof
compilation}\label{appendix-b.-native-resolution-bounds-and-proof-compilation}

\textbf{Theorem B.1.} Every UNSAT member of the native bridge encoding
with guarded decoders has an ordinary DAG-resolution refutation with
\(O(N^3)\) inferences and no extension variables.

Here the native encoding consists of complete bounded-fan-in gate blocks
for Section 3, explicit drive units \(U=1-d,D=W=d\), two identical
guarded decoder DAGs, and the asserted OR of their output XORs. There
are no extra primary restrictions. Any auxiliary wrapper requires its
own proof translation.

\emph{Proof.} We separate the selector derivations from decoder
reasoning. All local premises are the complete blocks in Section 2;
signed wires stand for their native literals. The following elementary
expansion rules will be used throughout.

\textbf{Local derivation rules.} For an AND tree with root \(a\) and
leaves \(l_1,\ldots ,l_s\), resolving down the tree gives every
\(\neg a \lor l_j\) and \(a \lor \neg l_1 \lor \ldots  \lor \neg l_s\).
The dual clauses hold for an OR tree. For a guard chain these give
\(\neg a \lor u\), every \(\neg a \lor \neg h_j\), and
\(\neg u \lor \bigvee_{j \in B} h_j \lor a\), where \(u\) is its live
child. They use existing gate variables and at most linear work per path
or combined clause. For a non-tautological requested clause whose
falsification gives a unit-propagation contradiction, resolve the final
conflict with its reasons in reverse propagation order. This derives a
subclause of the request in at most \(O(N)\) inferences. Retain the
stronger subclause and omit tautological goals. When a fixed number of
correlated gate inputs requires case splitting, branch on those inputs
and resolve the resulting constant-size tree. No tautological clause is
introduced as an axiom.

\textbf{Selector nonemptiness.} First take drive one and restrict to
\(P'_1=0\). The interface forces \(e_t=r_{t1}=1\) and every non-target
first local request to zero. Write \(p_j=P'_j\), \(z_{ij}=t'_{ij}\),
\(g_{ik}=\neg p_k \lor r_{ik}\), and \(H=\bigvee_i h'_i\). The symbols
\(g\) and \(h'\) are existing gate outputs; \(H\) below denotes a
clause, not a new variable. For \(j\ge 2\), derive

\[
\begin{aligned}
&\neg z_{ij}\lor g_{ik} &&(k\le j),\\
&\neg z_{ij}\lor p_{j+1}\lor\cdots\lor p_b\lor h'_i,\\
&\neg p_j\lor p_{j+1}\lor\cdots\lor p_b\lor H.
\end{aligned}
\]

For the first clause, assuming \(z_{ij}=1,g_{ik}=0\) forces \(p_k=1\)
and \(r_{ik}=0\). The earlier mask then forces the earlier local request
true, a contradiction; \(k=j\) uses the direct request factor and
\(k=1\) uses \(p_1=0\). These are RUP derivations. The first clauses and
zero later flags force every factor of \(h'_i\), giving the second
clause. Resolving through the OR tree for \(p_j\) gives the third.
Descending induction on \(j\) eliminates the later flags and yields
\(\neg p_j \lor H\). The known target enable also gives
\(p_2 \lor \ldots  \lor p_b \lor H\), since zero suffix flags force
\(h'_t\). Resolving these clauses derives \(H\); for one bus it derives
\(h'_t\). There are \(O(nb^2)=O(N^2)\) such macro clauses. Each RUP
macro expands into at most \(O(N)\) ordinary resolutions along its
reason trail.

\textbf{Healthy singleton.} The healthy first flag is one. Its
non-target first masks are zero, killing every later non-target local
contribution. The target mask is one. Inductively, the target's local
contribution at stage \(j\) equals \(r_{tj}\), the flag equals that
contribution, and the target's next mask is
\(r_{tj} \oplus \neg r_{tj}=1\). Each correlation uses only the constant
local XOR/OR truth table after preceding identities have been derived.
Every target qualifier factor is therefore one. For \(i\ne t\), assuming
\(h_i=1\) forces \(e_i=r_{i1}=1\) through its first qualifier factor,
contradicting \(x_i=0\) from the interface and first-flag cofactor. Thus
derive \(h_t=1\) and \(h_i=0\) for \(i\ne t\), and evaluate the healthy
decoder to obtain each \(c_k\). At most \(O(N)\) such gate identities
suffice; each identity is represented by its two clause directions, and
evaluation then follows the gate order.

\textbf{Healthy-one decoder outputs.} If \(c_k=1\), the forward decoder
clauses, \(H\), and \(\neg a_{\mathrm{root}}\) form the dual-Horn system
of Algorithm 1; add \(h'_t\) for one bus. An UNSAT family member has no
detecting set, so this system is inconsistent. Complementing every
variable makes it a Horn system. Mark variables true by the propagation
of {[}DG84{]}: whenever every negative literal of a clause is marked,
mark its positive literal. When this stops, the marked set satisfies
every clause that has a positive literal, so an unsatisfiable system
contains a clause without one whose variables are all marked. Resolving
each fired clause against the units of its negative literals derives its
positive literal, and the final clause then yields the empty clause.
Each clause is used at most once, so this refutation has at most one
inference per literal occurrence. Without the premise
\(\neg a_{\mathrm{root}}\), the same inferences derive
\(a_{\mathrm{root}}\) or a subclause of it, as in the cofactor lifting
below, in \(O(N)\) inferences. Decoder variables here are existing gate
outputs. Clauses for a multi-guard node are obtained by resolving along
its native AND tree.

\textbf{Healthy-zero decoder outputs.} If \(c_k=0\), associate a support
\(A_v\) with each faulty decoder node. A channel leaf has support
\(\{i\}\), zero has empty support, OR takes unions, and a guard removes
its blocked indices. In the one-bus case a guard on \(t\) gives empty
support. Derive

\[
\neg a_v\lor\bigvee_{i\in A_v}h'_i.
\]

For a channel leaf the displayed summary is the tautology
\(\neg h'_i \lor h'_i\); omit it. At its parent, the definition already
contains the leaf literal needed by the summary induction. A constant
zero uses its defining negative unit. At OR nodes, resolve the
output-to-children clause with nonleaf child summaries, retaining leaf
literals directly. At guards, transfer the child summary and remove
blocked leaves using \(a_v \to  \neg h'_j\); if the child is a leaf,
start from \(\neg a_v \lor h'_i\) in the guard definition. A one-bus
guard on \(t\) immediately yields \(\neg a_v\) from \(h'_t\). A
surviving root leaf supplies a true path for the reachable singleton or
target-plus-singleton. Since none detects, \(A_{\mathrm{root}}\) is
empty and the summary gives \(\neg a_{\mathrm{root}}\). Shared nodes
reuse their summaries. Thus all paired outputs agree, contradicting
detection.

\textbf{Cofactor assembly and cost.} For drive zero, or drive one with
\(P'_1=1\), the first flags agree. Derive equality of corresponding gate
outputs in topological order from the common inputs. Bounded fan-in
makes each step a constant-size derivation. The two cofactors in drive
one lift to complementary clauses and resolve to the empty clause.
Assumption discharge and restriction lifting can be made weakening-free:
keep the derived subclause whenever a pivot disappears. Equivalently,
lifting a refutation under \(P'_1=\varepsilon\) yields a subclause of
the complementary literal. Either it is empty already, or the two
cofactor literals resolve to the empty clause.

The selector, decoder summaries and equality steps fit \(O(N^2)\)
macros, each costing at most \(O(N)\) resolutions. There are only two
global cofactors. This proves the inference bound; total derived literal
occurrences are at most \(O(N^4)\). Encoded proof size and compiler
running time require separate accounting; neither is identified with the
cubic inference count. \ensuremath{\square}

\textbf{Theorem B.2 (native core with optional observations).} Retain
the native physical core, drive interface and paired guarded decoders of
Theorem B.1, replacing its final observation assertion by the wrapper of
Theorem A.2. Observed pairs are decoder outputs. Every UNSAT such
formula has an ordinary-resolution refutation using \(O(N_0^3+L_H)\)
inferences and no extension variables. Here \(N_0\) counts the native
core and observed output incidences, and \(L_H\) counts the wrapper. The
selected-observation variant of Corollary A.3 has the same bound.

\emph{Proof.} Observation projection makes an UNSAT wrapper equivalent
to the absence of any accepted output discrepancy. Fix a native
cofactor. When the first flags agree, gate congruence derives output
agreement from the common inputs. In the differing cofactor, the
physical clauses derive the healthy singleton and faulty nonemptiness,
with \(h'_t\) in the one-bus case. For a healthy-one accepted output,
its zero system is inconsistent: otherwise Theorem 4.1 would realize a
detecting input. Unit resolution and discharge of the zero-root
assumption therefore derive the faulty root true. For a healthy-zero
accepted output, the support-summary argument of Theorem B.1 gives empty
root support and derives the faulty root false. Healthy evaluation
supplies the matching unit in each case.

These derivations use only native physical and decoder clauses within
the cofactor, before any observation clause is used. They establish
equality of each accepted output pair, or stronger subclauses, within
the stated cubic budget. In Corollary A.3, this argument is applied only
to selected outputs; unselected outputs may still differ.

For an output pair \((u,v)\) with equality clauses \(\neg u \lor v\) and
\(u \lor \neg v\), and activity \(s\), resolve its discrepancy clauses
\(\neg s \lor u \lor v\) and \(\neg s \lor \neg u \lor \neg v\) against
these equalities. Two resolutions give \(\neg s \lor v\) and
\(\neg s \lor \neg v\); a third gives \(\neg s\). Propagate these units
through the requirement tree with two resolutions per internal node,
then against its positive root unit. For \(q\) leaves this suffix has at
most \(3q+2(q-1)+1=5q-1\) inferences after the equality clauses; an
identical-wire pair needs only its guard clauses to derive the negative
activity. In the selected variant, resolve the selected negative
activities against the added disjunction instead.

For a weakening-free construction, append the same suffix inside each
native cofactor, use stronger subclauses whenever a resolution pivot
disappears, and lift the two resulting refutations as in Theorem B.1.
The constant number of cofactors changes only the constant in
\(O(L_H)\). Internal optional-activity clauses need not be used, so
their arbitrary connectivity, including cycles, causes no additional
proof cost. \ensuremath{\square}

This theorem requires the native core variables and definitions. It does
not establish a simulation for compact physical rewrites eliminating
those wires. The finite suffix check validates its new local
resolutions; it does not constitute an implementation of a general
wrapper compiler.

By {[}PD11{]}, CDCL with restarts polynomially simulates resolution, so
the family has no proof-length separation from CDCL. That does not mean
a fixed solver heuristic finds the proof. The SATLIB anchors have
checked ordinary refutations of 12,100 inferences (\texttt{bf0432-007})
and 887 inferences (\texttt{ssa0432-003}).

\textbf{Executable answer certificates.} The certified entry point runs
the structural solver and requires independent validation before
returning SAT or UNSAT. SAT certificates contain a complete assignment.
The native proof compiler implements Theorem B.1 using gate congruence,
last-active-bus induction, guarded-decoder summaries, and the two
first-flag cofactors. It uses no SAT solver. Correlated gate identities
split on at most five local inputs; all assumptions are discharged into
proved clauses. Shared physical DAGs are traversed with memoization
rather than unfolded into paths. A supplied native circuit description
is checked against every original clause, or the exposed-wrapper
recognizer recovers the roles. Aliases and projected observation units
are themselves derived. The compiler emits ordinary resolution over the
original clauses and variables.

The checker uses only Python's standard library: it verifies the input
and proof hashes, every signed pivot and exact binary resolvent, and the
final empty clause. It imports neither the recognizer nor a SAT solver
and uses explicit validation that remains active under
\texttt{python\ -O}. No extension variables are accepted.

The native compiler's schedule has \(O(N^2)\) macros, each with a
constant local case tree and \(O(N)\) resolution expansion. It therefore
realizes the \(O(N^3)\) inference and \(O(N^4)\) literal-storage bounds.
These are proof-size bounds. For propagation, the active database
contains the original clauses and completed lemma conclusions, including
the constant-size local case trees: \(O(N^2)\) clauses of width at most
\(O(N)\). Intermediate resolution clauses are stored in the proof DAG
and are not automatically activated. Each RUP check initially scans the
active database, then revisits a clause only when one of its literals
becomes false. Each literal can trigger this revisit once, so a clause
is inspected at most \(O(N)\) times, at \(O(N)\) literal cost per
inspection. One check therefore costs at most \(O(N^4)\), and \(O(N^2)\)
checks give a conservative \(O(N^6)\) kernel allowance with
constant-cost hash operations. This is a word-operation allowance, not
an unconditional worst-case bound for Python hashing; recognition is
charged separately. The Python native compiler and its input-format
documentation are not included in this source archive; the selected Lean
resolution results are available through the records in Section 13.

Structural-only certification uses this compiler and returns OPEN on
unsupported representations. Automatic mode can instead use a bounded
Glucose3 run, expanded from RUP into ordinary resolution, for compact or
other recognized representations outside the native compiler. That
fallback has no polynomial proof-discovery guarantee. If proof
production exceeds its budget or checking fails, the entry point returns
OPEN. Answer certification and independent verification of recovered
family membership remain separate contracts.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Appendix C. Finite validation and certificate
controls}\label{appendix-c.-finite-validation-and-certificate-controls}

\textbf{Correctness checks.} These were run on the reference
implementation; the evidence is listed in Section 13.

\begin{itemize}
\tightlist
\item
  17 exhaustive reachability checks on small circuits.
\item
  200 random guarded decoders, with 4,162 eligible-set rows and 1,200
  fixed points.
\item
  All 512 qualifier assignments of the c432 decoder.
\item
  86 complete generated CNFs (32 SAT, 54 UNSAT) up to 16 channels, 32
  buses, and 22,820 variables. Every SAT model was checked against every
  clause.
\item
  494 unique-set decoders.
\item
  138 compact-composition cases.
\item
  336 translated formulas for the NP-completeness reduction.
\end{itemize}

The separate extension module checks the constructions against
exhaustive Boolean evaluation. The deterministic seed is
\texttt{20261009}:

\begin{itemize}
\tightlist
\item
  All 1,094 nonempty simple graphs on two through five vertices: 33,804
  set evaluations confirm the exact graph-cover bijection, counts and
  minima.
\item
  250 dual-Horn inputs, including units, tautologies and empty clauses:
  1,890 assignment rows confirm Proposition 5.2.
\item
  400 bitset, 400 formula-forest and 400 bounded-AND decision checks,
  compared with exhaustive evaluation over 22,698 reachable-set rows;
  1,200 additional checks of sparse zero-output compilation.
\item
  13,932 rows check the guarded-expansion identity on random DAGs with
  at most three live ANDs; a fixed two-leaf conjunction requires the
  predicted nonsingleton witness. Four malformed/out-of-scope decoder
  controls reject.
\item
  Seven native CNFs from the graph and dual-Horn generators (five SAT,
  two UNSAT) agree with the existing recognizer, MiniSat and Glucose.
  All 15 SAT models satisfy every clause. Both UNSAT inputs also have
  independently replayed ordinary resolution proofs with no extension
  variables. The graph restriction used in Theorem 6.9 is checked on all
  28 enable assignments for three small graphs. An unexplained primary
  restriction is rejected by the recognizer.
\end{itemize}

These finite checks exercise the semantic algorithms and the native
embedding. They do not test an exponential DNNF lower bound empirically.
The extension kernels take supplied DAG roles; they are separate from
the native recognizer used for the timing panel in Section 9.

\textbf{Certificate checks.} The certified entry point checks four
generated SAT models and ten generated UNSAT refutations, covering one,
three and five buses, both drives, auxiliary chains, and a signed
variable renaming. The UNSAT proofs have 16 to 33,321 resolution
inferences. Both SATLIB anchors also pass through the certified
dispatch. Out-of-scope input and a forced proof timeout return OPEN. The
standalone checker passes 21 controls, including rejection of 18
corrupted proofs, models or bindings; every control is repeated with
Python assertions disabled. These checks establish the reported
executable behavior, while the correctness theorem remains the argument
in Sections 4--7 and Appendices A--B.

\textbf{Native structural proof compilation.} A separate suite checks 80
native CNFs: 48 UNSAT refutations and 32 SAT models, all agreeing with
MiniSat. Fifty-six drive-one answers are also compared with exhaustive
reachable-set evaluation; 19 use the drive-zero rule and five larger
chain instances use the family theorem. The suite includes 48 seeded
guarded DAGs, shared nodes, overlapping guards, multiple outputs and
driver channels, both drives, and signed renaming. Channel and bus
counts grow independently, up to 64 channels and 16 buses. The emitted
refutations contain 9 to 24,767 inferences. Every producer runs with SAT
library imports blocked, and every certificate is replayed with Python
assertions disabled. The 14 exposed-wrapper inputs also pass through the
compiler. Additional controls check five-input gates, depth 2,200, and
Fibonacci DAG sharing; malformed records, two live children and extra
primary restrictions return OPEN. These finite checks validate the
tested proofs; the uniform inference bound follows from the
construction.

\textbf{Gate-basis and parameterized-boundary checks.}

\texttt{check\_decoder\_complexity\_boundary.py} checks Theorems
7.5--7.6 through independent graph and truth-table oracles. It exhausts
all labeled graphs with edges only between color classes of sizes (1),
(2), (1,1), (1,2), (2,2), (1,1,1), (1,2,2), and (2,2,2): 4,384 graphs in
total. For every graph it tests every target-containing eligible set,
giving 270,702 graph/set pairs. All detecting sets match the clique
bijection. The existing bounded-AND algorithm agrees in 8,768 decisions
across one and two buses. A further 146 decisions check the ordinary-to-
colored Clique reduction. The suite also checks all seven proper gate
bases on 1,680 generated decisions against 29,328 reachable truth-table
rows, plus explicit boundary and rejection controls.

On 24 native controller CNFs, MiniSat and Glucose agree with the graph
oracle in every case (16 SAT, 8 UNSAT). Each solver's SAT model
satisfies every original clause, and every supplied-DAG SAT witness also
has a clause-checked native realization with its faulty qualifiers
fixed. The native proof compiler's guarded scope is unchanged. These
finite checks validate the constructions and algorithms; the hardness
and asymptotic bounds follow from the reductions above.

\subsection{Appendix D. Compatible paths and zero
constraints}\label{appendix-d.-compatible-paths-and-zero-constraints}

This appendix studies the simultaneous cofactor test in Theorem 7.9. All
algorithms receive their guarded DAGs and constraints explicitly.

\subsubsection{D.1. Limits of two immediate
shortcuts}\label{d.1.-limits-of-two-immediate-shortcuts}

For \(F=(s \land \neg p) \lor (s \land \neg q \land \neg t)\), the set
\(K=\{s,p\}\) distinguishes the target cofactors, but the empty set and
every non-target singleton do not. The greatest zero model of
\(F_1=s \land \neg p\) sets all of \(s,p,q\) true, where \(F_0\) is also
zero. Thus neither singleton testing nor evaluating only the greatest
zero model decides the simultaneous condition.

\textbf{Proposition D.1 (an exact dual-Horn projection obstruction).} A
stuck-at discrepancy relation of an unshared guarded formula need not
have a dual-Horn CNF representation on the same channel variables, even
with existential auxiliary variables.

\emph{Proof.} Take

\[
\begin{aligned}
Q={}&(s\land\neg p\land\neg q)\\
 &\lor(s\land\neg p\land\neg t)\\
 &\lor(s\land\neg q\land\neg t).
\end{aligned}
\]

Its discrepancy relation is \(s \land (p \oplus q)\). The sets
\(\{s,p\}\) and \(\{s,q\}\) belong to it but their union does not.
Models of a dual-Horn formula are closed under coordinatewise union: for
a clause with a negative literal, a union making its variable true
contains a constituent model making that variable true, which supplies a
positive literal. Positive-only clauses are preserved as well.
Existential projection preserves this property by taking the union of
two satisfying extensions. The discrepancy relation therefore has no
such representation. \ensuremath{\square}

The obstruction concerns an exact representation of all witnesses on
these coordinates. It does not exclude decision reductions, several Horn
queries, or other algorithms.

\subsubsection{D.2. Branching on multi-positive zero
clauses}\label{d.2.-branching-on-multi-positive-zero-clauses}

Let \(C\) be a guarded DAG, with target value \(v\) on the true side,
and let \(Z\) be an explicitly supplied dual-Horn system on the channels
and private auxiliary variables, with its target fixed to \(1-v\).
Compatibility asks for a non-target channel set \(K\) such that
\(C_v(K)=1\) and \(K\) extends to a model of \(Z\); nonemptiness of
\(K\) may additionally be required. The two copies share only the
non-target channels. For detection use the opposite cofactor's exact
zero system as \(Z\).

Let \(G\) include the channel count, all nodes and incidences of \(C\),
and all variables and literal incidences of \(Z\). Normalize duplicate
literals and remove tautological clauses. Let \(k\) count its clauses
with at least two positive literals, and let their positive-literal
counts be \(d_1,\ldots ,d_k\). Set \(D=\prod_i d_i\), with empty product
one. Auxiliary activity literals count toward these parameters.

\textbf{Theorem D.2 (few multi-positive clauses).} Compatibility is
decidable, with a witness, in \(O(D(n+1)G)\) time and \(O(G)\) working
words. If every \(d_i\le d\), this is \(O(d^k(n+1)G)\). For full
single-output stuck-at detection, the costs of the two directions add.

\emph{Proof.} An empty clause immediately rejects. For each
multi-positive clause use the identity

\[
(\neg a\lor b_1\lor\cdots\lor b_d)=\bigvee_j(\neg a\lor b_j).
\]

For a positive-only clause use the corresponding choice of a positive
unit. Distributing the choices across clauses expresses the system as an
existential choice of \(D\) strengthened systems. A branch implies
\(Z\). Every model of \(Z\) satisfies a branch: choose a true positive
when \(a\) is true, and any positive when \(a\) is false. Keeping the
negative literal is essential in the latter case. Stream these choices
rather than materializing their disjunction.

Every strengthened system consists of units and implications
\(\neg a \lor b\). Draw an edge \(b \to  a\) for propagation of false
values. Let \(S\) contain negative-unit variables and \(R\)
positive-unit variables, including the opposite target fixing. Write
\(\operatorname{Reach}(X)\) for the vertices reachable from \(X\),
including \(X\). Added negative units \(B\) and positive units \(H\) are
consistent exactly when

\[
\operatorname{Reach}(S\cup B)\cap(R\cup H)=\varnothing.
\]

Necessity follows by propagation; for sufficiency set exactly the
complement of the reachability set true. This satisfies every
implication and unit and is the greatest model. Reject any branch with
\(\operatorname{Reach}(S) \cap R\) nonempty.

For a candidate non-target head \(s\), take \(H=\{s\}\). Reject it if
the base closure reaches a required positive. A reverse traversal from
\(R \cup H\) computes all variables \(U\) whose falsification would
force a required positive false. Delete every guard node containing a
non-target guard in \(U\). Treat target guards according to \(v\),
independently of the opposite target coordinate. A topological traversal
then determines whether the root has a path to a leaf labelled \(s\).

This deletion is exact because graph reachability is additive:
\(\operatorname{Reach}(S \cup B) = \operatorname{Reach}(S) \cup \bigcup_{j \in B} \operatorname{Reach}(\{j\})\).
Any surviving path's guard units are consistent with the required head
and the binary system. Recover the path, propagate its negative units,
and take the greatest model to construct \(K\).

A true target leaf is a constant terminal, permitted only when \(v=1\).
If nonemptiness is required, for each non-target channel \(s\) require
it true and allow either leaf \(s\) or that constant terminal. Every
nonempty constant-terminal witness supplies such an \(s\). If empty
\(K\) is permitted, add one pass with \(H\) empty and only the constant
terminal allowed. Thus at most \(n+1\) traversals suffice per branch. An
existing compatible model selects a strengthened branch and a support
path surviving the appropriate pass, proving completeness. Soundness
follows from the recovered path and its model of the strengthened
system.

Each traversal and witness reconstruction costs \(O(G)\). Branches and
heads are processed sequentially, with \(O(G)\) working storage. \ensuremath{\square}

This is fixed-parameter tractable in \((k,d)\), and in \(k\) for fixed
\(d\). With unbounded \(d\le G\) it supplies an XP bound in \(k\).
Equivalently, \(r=\sum_i\lceil\log_2 d_i\rceil\) gives the bound
\(O(2^r(n+1)G)\). Nonemptiness is handled by candidate enumeration and
need not be charged as an extra wide clause. For two cofactors with
products \(D_0,D_1\), full detection costs \(O((D_0+D_1)(n+1)G)\); a
cheap direction alone is insufficient when it finds no witness.

The case \(k=0\) is a binary implication system with units, a stricter
condition than dual-Horn 2-CNF, which can contain positive clauses of
size two. It is also stricter than unary channel guards: the zero
encoding of a unary guard is
\(\neg a_{\mathrm{child}} \lor h_{\mathrm{guard}} \lor a_{\mathrm{parent}}\),
with two positive literals. For example, requiring
\((s \land \neg p) \land \neg q\) to be zero forces \(s\) false when
both \(p\) and \(q\) are false, but not when only one is false. Unary
guards therefore do not imply additive closure.

\subsection{AI assistance}\label{ai-assistance}

OpenAI Codex assisted with mathematical exploration, Lean formalization,
and manuscript preparation. The author reviewed the AI-assisted material
and takes full responsibility for the manuscript.

\subsection{References}\label{references}

\begin{itemize}
\tightlist
\item
  {[}Sha26a{]} I. A. Shaik. Exact fault images in priority controllers.
  Lean 4 formalization, Palomar Registry, PALOMAR-2026-10-19-000010,
  version 1, 2026.
  \href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-19-000010&version=1}{Immutable
  registry record}.
\item
  {[}Sha26b{]} I. A. Shaik. Guarded detection and constrained
  eligible-set extensions. Lean 4 formalization, Palomar Registry,
  PALOMAR-2026-10-19-000014, version 1, 2026.
  \href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-19-000014&version=1}{Immutable
  registry record}.
\item
  {[}Sha26c{]} I. A. Shaik. Canonical streaming enumeration of eligible
  detections. Lean 4 formalization, Palomar Registry,
  PALOMAR-2026-10-19-000016, version 2, 2026.
  \href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-19-000016&version=2}{Immutable
  registry record}.
\item
  {[}Sha26d{]} I. A. Shaik. Forest detection and attained healthy-zero
  maximum weight. Lean 4 formalization, Palomar Registry,
  PALOMAR-2026-10-20-000013, version 1, 2026.
  \href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-20-000013&version=1}{Immutable
  registry record}.
\item
  {[}Sha26e{]} I. A. Shaik. Dual-Horn models and vertex covers in
  priority controllers. Lean 4 formalization, Palomar Registry,
  PALOMAR-2026-10-20-000015, version 1, 2026.
  \href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-20-000015&version=1}{Immutable
  registry record}.
\item
  {[}Sha26f{]} I. A. Shaik. Critical recovery, query lower bounds and
  binary-native width. Lean 4 formalization, Palomar Registry,
  PALOMAR-2026-10-22-000011, version 1, 2026.
  \href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-22-000011&version=1}{Immutable
  registry record}.
\item
  {[}Sha26g{]} I. A. Shaik. Bounded conjunction and proper-basis
  algorithms. Lean 4 formalization, Palomar Registry,
  PALOMAR-2026-10-21-000014, version 1, 2026.
  \href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-21-000014&version=1}{Immutable
  registry record}.
\item
  {[}Sha26h{]} I. A. Shaik. Ordinary resolution for native encodings and
  observation wrappers. Lean 4 formalization, Palomar Registry,
  PALOMAR-2026-10-21-000016, version 1, 2026.
  \href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-21-000016&version=1}{Immutable
  registry record}.
\item
  {[}BCMS15{]} S. Bova, F. Capelli, S. Mengel, F. Slivovsky. A strongly
  exponential separation of DNNFs from CNF formulas. arXiv:1411.1995v3,
  revised 19 February 2015.
  \href{https://arxiv.org/pdf/1411.1995v3}{Author paper, Theorems 4--5}.
\item
  {[}CAB90{]} S. Chakradhar, V. Agrawal, M. Bushnell. Polynomial time
  solvable fault detection problems. FTCS 1990.
\item
  {[}CHKX06{]} J. Chen, X. Huang, I. A. Kanj, G. Xia. Strong
  computational lower bounds via parameterized complexity. JCSS 72(8),
  1346--1367, 2006.
  \href{https://www.cs.lafayette.edu/~gexia/research/jcss72_8.pdf}{Author
  manuscript, Theorems 4.5 and 5.5}.
\item
  {[}DG84{]} W. Dowling, J. Gallier. Linear-time algorithms for testing
  the satisfiability of propositional Horn formulae. J. Logic
  Programming 1(3), 1984.
\item
  {[}DGS14{]} B. Dilkina, C. P. Gomes, A. Sabharwal. Tradeoffs in the
  complexity of backdoors to satisfiability: dynamic sub-solvers and
  learning during search. Annals of Mathematics and Artificial
  Intelligence 70, 399--431, 2014.
  \href{https://www.cs.cornell.edu/gomes/pdf/2014_dilkina_amai_dynamic.pdf}{Paper}.
\item
  {[}FL91{]} F. J. Ferguson, T. Larrabee. Test pattern generation for
  realistic bridge faults in CMOS ICs. ITC 1991.
\item
  {[}FT82{]} H. Fujiwara, S. Toida. The complexity of fault detection
  problems for combinational logic circuits. IEEE Trans. Computers
  C-31(6), 1982.
\item
  {[}Fri73{]} A. D. Friedman. Easily testable iterative systems. IEEE
  Trans. Computers C-22(12), 1973.
\item
  {[}Fuj90{]} H. Fujiwara. Computational complexity of
  controllability/observability problems for combinational circuits.
  IEEE Trans. Computers 39(6), 1990.
\item
  {[}GHR95{]} R. Greenlaw, H. J. Hoover, W. L. Ruzzo. Limits to Parallel
  Computation: P-Completeness Theory. Oxford University Press, 1995.
  \href{https://homes.cs.washington.edu/~ruzzo/papers/limits.pdf}{Author
  copy, Theorem 6.2.2 and proof}.
\item
  {[}Gol77{]} L. M. Goldschlager. The monotone and planar circuit value
  problems are log space complete for P. ACM SIGACT News 9(2), 25--29,
  1977. \href{https://doi.org/10.1145/1008354.1008356}{Paper}.
\item
  {[}HH95{]} M. C. Hansen, J. P. Hayes. High-level test generation using
  symbolic scheduling. ITC 1995.
\item
  {[}HLW06{]} S. Hoory, N. Linial, A. Wigderson. Expander graphs and
  their applications. Bulletin of the AMS 43(4), 439--561, 2006.
  \href{https://www.cs.huji.ac.il/~nati/PAPERS/expander_survey.pdf}{Author
  paper, Construction 8.1 and Theorem 8.2}.
\item
  {[}HYH99{]} M. C. Hansen, H. Yalcin, J. P. Hayes. Unveiling the
  ISCAS-85 benchmarks: a case study in reverse engineering. IEEE Design
  \& Test 16(3), 1999.
  \href{https://tumbleweed.nu/r/iscas.restore/doc/trunk/c432b.v}{Author
  behavioral model}.
\item
  {[}IA96{]} M. A. Iyer, M. Abramovici. FIRE: a fault-independent
  combinational redundancy identification algorithm. IEEE Trans. VLSI
  4(2), 1996.
\item
  {[}IMS19{]} A. Ignatiev, A. Morgado, J. Marques-Silva. RC2: An
  efficient MaxSAT solver. Journal on Satisfiability, Boolean Modeling
  and Computation 11(1), 53--64, 2019.
  \href{https://pysathq.github.io/docs/html/api/examples/rc2.html}{Implementation
  and documentation}.
\item
  {[}IS75{]} O. Ibarra, S. Sahni. Polynomially complete fault detection
  problems. IEEE Trans. Computers C-24(3), 1975.
\item
  {[}Ima21{]} G. E. Imaz. The Horn non-clausal class and its
  polynomiality. arXiv:2108.13744, 2021.
\item
  {[}Kar72{]} R. M. Karp. Reducibility among combinatorial problems. In
  \emph{Complexity of Computer Computations}, 85--103, 1972.
  \href{https://doi.org/10.1007/978-1-4684-2001-2_9}{Paper}.
\item
  {[}Kin92{]} N. G. Kinnersley. The vertex separation number of a graph
  equals its path-width. IPL 42(6), 1992.
\item
  {[}Lar92{]} T. Larrabee. Test pattern generation using Boolean
  satisfiability. IEEE Trans. CAD 11(1), 1992.
\item
  {[}Li05{]} J.-F. Li. Testing priority address encoder faults of
  content addressable memories. ITC 2005.
\item
  {[}OSS24{]} S. Ordyniak, A. Schidler, S. Szeider. Backdoor DNFs. JCSS
  144, Article 103547, 2024.
  \href{https://doi.org/10.1016/j.jcss.2024.103547}{Published paper}.
\item
  {[}PB83{]} J. S. Provan, M. O. Ball. The complexity of counting cuts
  and of computing the probability that a graph is connected. SIAM
  Journal on Computing 12(4), 777--788, 1983.
  \href{https://doi.org/10.1137/0212053}{Paper}.
\item
  {[}PCK99{]} M. R. Prasad, P. Chong, K. Keutzer. Why is ATPG easy? DAC
  1999.
\item
  {[}PD11{]} K. Pipatsrisawat, A. Darwiche. On the power of
  clause-learning SAT solvers as resolution engines. AIJ 175, 2011.
\item
  {[}Sha26B{]} I. A. Shaik. Guarded Reachability: Algorithms,
  Conditional Bounds, and Selector Costs. Manuscript, 2026.
\item
  {[}Sha26C{]} I. A. Shaik. Explicit and Compact Guarded Factors:
  Interaction Graphs and Shared Interfaces. Manuscript, 2026.
\item
  {[}Sha26S{]} I. A. Shaik. Structural SAT Algorithms and Resolution:
  Companion Results. Technical note, 2026.
\item
  {[}Sha26U{]} I. A. Shaik. What Decides SATLIB? A Certified Structural
  Audit and an Exact Tractable Family of Priority-Controller Fault
  Formulas. Research manuscript, 2026.
\item
  {[}WHH14{]} N. Wetzler, M. J. H. Heule, W. A. Hunt, Jr.~DRAT-trim:
  Efficient checking and trimming using expressive clausal proofs. SAT
  2014, LNCS 8561, 422--429.
  \href{https://www.cs.utexas.edu/~marijn/publications/drat-trim.pdf}{Author
  paper, Sections 1--3}.
\end{itemize}

\end{document}